\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ch}{\chi}
\newcommand{\tn}[1]{\texttt{#1}}
\newcommand{\jac}[2]{\left(\frac{#1}{#2}\right)}

\begin{document}

\title[Variants of Williams numbers]{Variants of Williams numbers: order two, rigid Carmichael
numbers and Frobenius congruences with Jacobi symbol $-1$}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 25 December 2026; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25622092}{10.5281/zenodo.25622092}}


\begin{abstract}
A Williams number is an odd squarefree composite $n$ with $p-1\mid n-1$ and $p+1\mid n+1$ for every
prime $p\mid n$. No Williams number is known; Shunia has given, in an unrefereed preprint whose analytic
inputs are recent announced theorems, a lower bound $T^{c}$ for the number of them up to $T$. We prove
some unconditional facts about Williams numbers and their relatives, and some conditional counts. A
Williams number $n$ satisfies $n\equiv p$ or $n\equiv p+(p^2-1)/2\pmod{p^2-1}$ at each prime factor, and
it is a Carmichael number of order two in Howe's sense exactly when the first case holds at every prime
factor; consequently it is never of order two when it has an even number of prime factors, and always when
$n\equiv3$ or $5\pmod 8$. An integer $n\ge2$ is prime or a Carmichael number of order two if and only
if the characteristic polynomials of $A^n$ and $A$ agree modulo $n$ for every $2\times2$ integer matrix
$A$, and also if and only if their traces agree. We record inclusions and separating examples between
Williams numbers, Howe's rigid Carmichael numbers of order two, McIntosh's super-Carmichael numbers and
integers with $p^2-1\mid n^2-1$ at every prime factor, and we prove a Frobenius congruence for integers with
$p^2-1\mid n-p$ at every prime factor and discriminants that are non-residues at every prime factor.
Assuming the conclusion of Shunia's Theorem~1.1, the conclusion of his Proposition~6.3, the existence of
the data that, on our reading, his proof constructs, or the existence of a variant of those data with one
auxiliary prime in another class, which is established nowhere on paper, we obtain lower bounds $T^{c}$ for
the numbers up to $T$ of: Carmichael numbers with $p^2-1\mid n^2-1$ at every prime factor; integers passing
Grantham's Frobenius test with Jacobi symbol $-1$ for every quadratic of a given discriminant, for the
discriminants that are non-residues at every prime of one of the residue classes of his Proposition~6.3; rigid Carmichael
numbers of order two, hence super-Carmichael numbers; and Williams numbers that are not Carmichael numbers of
order two. All twenty formal statements of these results have been proved in Lean and accepted
by the verifier of the Prove2Me platform; the formal counts carry no hypothesis only because their proofs
import the platform's formal theorems stating Shunia's results, or the formal statement of the last hypothesis
(A23), which rest on unrefereed formal proofs of the generalised and extended Riemann hypotheses.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Williams numbers and their relatives}

In 1977 H.~C. Williams \cite{Wil} asked whether a Carmichael number can satisfy a Lucas congruence for a
discriminant of Jacobi symbol $-1$, and showed that such a number must have an odd number of prime factors
and satisfy $p-1\mid n-1$ and $p+1\mid n+1$ for every prime $p\mid n$ (we follow Shunia's account
\cite[Section~1]{Shu}). Following McIntosh and Dipra \cite[Section~1]{MD}, after Echi's
``1-Williams numbers'', and Shunia \cite[Section~1]{Shu}, we call an odd squarefree composite $n$ with
\begin{equation}\label{eq:williams}
p-1\mid n-1,\qquad p+1\mid n+1\qquad\text{for every prime }p\mid n
\end{equation}
a \emph{Williams number}. McIntosh and Dipra \cite[Abstract]{MD} report that there are none below $2^{64}$,
Vakil \cite{Vak} reports that none of the $308\,279\,939$ Carmichael numbers below $10^{24}$ is one, and no
Williams number is known. Shunia \cite[Theorem~1.1]{Shu} proves that for some absolute $c>0$ and all
large $T$ at least $T^{c}$ squarefree composites $n\le T$ have every prime factor $p\equiv11\pmod{24}$ and
\begin{equation}\label{eq:S}
p^2-1\mid n-p\qquad\text{for every prime }p\mid n,
\end{equation}
and that these are Williams numbers. His proof uses, as theorems, an extended Riemann hypothesis announced
by OpenAI and a comparison theorem of Hughes (Section~\ref{ss:rests}). Ivanov \cite[Theorem~1]{Iva}
announces, with a Lean formalisation that we have not examined, infinitely many Williams numbers without
any analytic hypothesis and without a count. In an unrefereed preprint Cappello \cite{Cap}, assuming the generalised
Riemann hypothesis, obtains for almost every weight $a$ up to $(\tau\log X/\log\log X)^{1/\tau}$ (with
$0<\tau<1$ fixed) $X^{1-\tau+o(1)}$ squarefree composites $n\le X$, all of whose prime factors exceed $a$, with
$p^2-a^2\mid n-p$ at every prime $p\mid n$; his argument does not prescribe a single weight, so it gives nothing
for $a=1$, the case of \eqref{eq:S}.

Howe \cite{How} defined a \emph{Carmichael number of order $m$}: a positive composite $n$ such that
$x\mapsto x^n$ is an endomorphism of every $\Z/n\Z$-algebra generated as a $\Z/n\Z$-module by $m$
elements; he called such an $n$ \emph{rigid} if $n\equiv1\pmod{p^r-1}$ for every prime $p\mid n$ and
every $1\le r\le m$, and wrote \cite[p.~1712]{How}: ``We would like to replace the heuristic arguments of
this paper with actual proofs, but that seems to be difficult.'' Shunia's integers satisfy $n\equiv
p\pmod{p^2-1}$ at every prime factor and are Carmichael numbers of order two \cite[Corollary~1.3]{Shu};
they are never rigid. McIntosh \cite{McI} called an (odd) squarefree composite $N$ with $p\pm1\mid N-1$
at every prime factor a \emph{super-Carmichael number}, and McIntosh and Dipra \cite[Section~5]{MD} write:
``It is unknown if there are infinitely many sC numbers.'' M\"uller \cite[pp.~254--255, 260]{Mu1} already
called the existence of Williams numbers (the strong $1$-Dickson pseudoprimes of type~II of \cite{Mu1}) an open
problem.

This paper collects what can be said about Williams numbers of the two local \emph{types} at a prime
(Lemma~\ref{lem:residues}), about their relation to Howe's order two, and about four relatives:
\emph{S-numbers} (squarefree composites with \eqref{eq:S}), rigid Carmichael numbers of order two,
super-Carmichael numbers, and \emph{Q2-numbers} (squarefree composites with $p^2-1\mid n^2-1$ at every
prime factor; at $d=2$ these are the ``rigid Carmichael numbers of order $d$'' of Bae, Hu and Sha
\cite[p.~14]{BHS}, which are not Howe's rigid numbers). Nothing here exhibits a Williams number, an
S-number or a rigid Carmichael number of order two of a new kind; several of our unconditional results are
statements about objects of which no instance is known.

\subsection{Results}\label{ss:results}

The unconditional results are these.
\begin{enumerate}[label=(\Alph*)]
\item \emph{Local types and order two} (Sections~\ref{sec:elem}--\ref{sec:types}). At a prime $p$ of a
Williams number $n$, either $n\equiv p$ (type~S) or $n\equiv p+(p^2-1)/2\pmod{p^2-1}$ (type~T); the type
is decided by a $2$-adic rule due to Shunia (Proposition~\ref{prop:typerule}); the set of primes of type~S
is empty or is the set of primes $p$ of the highest $2$-adic level $v_2(p-s)$, where $n\equiv s\pmod 4$
(Theorem~\ref{thm:patterns}). A Williams
number is a Carmichael number of order two if and only if every prime factor is of type~S; this never
happens when the number of prime factors is even, and always happens when $n\equiv 3,5\pmod 8$
(Theorem~\ref{thm:classif}).
\item \emph{Matrices} (Section~\ref{sec:matrix}). For $n\ge2$: $\ch_{A^n}\equiv\ch_A\pmod n$ for every
$A\in M_2(\Z)$ if and only if $n$ is prime or a Carmichael number of order two; the same holds with the
trace alone (Theorems~\ref{thm:matrix} and~\ref{thm:trace}).
\item \emph{Inclusions, examples, sign patterns} (Section~\ref{sec:elem}): Propositions~\ref{prop:snum},
\ref{prop:incl}, \ref{prop:examples} and~\ref{prop:signs}.
\item \emph{Quadratic rings} (Section~\ref{sec:quad}). A squarefree composite $n$ is a Q2-number if and only
if $\alpha^{n^2}=\alpha$ in $(\Z/n\Z)[x]/(x^2-Px+Q)$ for all $P,Q$ with $P^2-4Q$ prime to $n$
(Theorem~\ref{thm:quadorders}); and an S-number satisfies $x^n\equiv P-x\pmod{n,\,x^2-Px+Q}$ whenever
$P^2-4Q$ is a non-residue at every prime factor (Theorem~\ref{thm:frobinert}).
\end{enumerate}
The counts are conditional, on hypotheses stated in Section~\ref{ss:rests}:
\begin{enumerate}[label=(\Alph*),resume]
\item at least $T^{c}$ Carmichael numbers up to $T$ that are Q2-numbers (Theorem~\ref{thm:carmq2});
\item for every discriminant $D$ that is a non-residue at all primes of one of Shunia's classes, at least
$T^{c}$ S-numbers up to $T$ that pass Grantham's Frobenius test, with Jacobi symbol $-1$, for every monic
quadratic of discriminant $D$ (Theorem~\ref{thm:frobcount}, Corollary~\ref{cor:grantham}), among them
Grantham's polynomial $x^2+5x+5$;
\item at least $T^{c}$ rigid Carmichael numbers of order two up to $T$, all with prime factors
$\equiv11\pmod{24}$, hence super-Carmichael numbers (Theorem~\ref{thm:rigidcount},
Corollary~\ref{cor:rigidcons});
\item at least $T^{c}$ Williams numbers up to $T$ that are \emph{not} Carmichael numbers of order two
(Theorem~\ref{thm:rootcount}, Corollary~\ref{cor:notorder2}).
\end{enumerate}

\subsection{What each count rests on}\label{ss:rests}

Each count is proved here as an implication from one of four hypotheses, which we state precisely in
Sections~\ref{sec:counts} and~\ref{sec:assembly}:
\begin{itemize}
\item (W1), the conclusion of Shunia's Theorem~1.1 \cite{Shu}, for result (E);
\item (W2), the conclusion of his Proposition~6.3 \cite{Shu}, for (F);
\item (A11), the existence for all large $X$ of the data that Shunia's proof constructs in his
Sections~6.1--6.4 before his assembly (Definition~\ref{def:datum}), for (G);
\item (A23), the same with the auxiliary ``root'' prime in the class $23$ instead of $11$ modulo $24$ and
two congruences weakened accordingly, for (H).
\end{itemize}
(A11) is not a numbered statement of \cite{Shu}: on our reading of his text, field by field, it is what his
proof of Theorem~1.1 establishes on the way (Remark~\ref{rem:A11}). (A23) is established neither in \cite{Shu} nor here, although its formal statement is proved on the
Prove2Me platform by a formal proof that rests on unrefereed formal proofs, Section~\ref{sec:formal}:
Remark~\ref{rem:A23} explains
why Shunia's argument, with one congruence changed, should give it, and where the root's class enters;
that is not a proof.

Shunia's paper is a preprint and has not been refereed. Its two recent analytic inputs are, in his
description \cite[Section~1.4]{Shu}, Hughes's comparison theorem for one shifted prime
\cite[Theorem~3]{Hug} and the extended Riemann hypothesis for Dedekind zeta functions with its Dirichlet
consequence, announced by OpenAI (see \cite[ref.~18]{Shu}); he uses them ``as theorems from the cited
releases''. Proofs of the generalised Riemann hypothesis
for Dirichlet $L$-functions formalised in the Lean proof assistant were announced in November 2026 by
Alp\"oge \cite{Alp} and in December 2026 by OpenAI (see \cite[ref.~18]{Shu}). None of these has been
refereed, and we do not use them: no count of this paper assumes GRH directly, and none is unconditional.
The formal statements of the counts (Section~\ref{sec:formal}) carry no hypothesis only because their
formal proofs import public theorems of the Prove2Me platform that state (W1), (W2) and (A11) without
hypothesis, and a theorem of this project that states (A23) without hypothesis; the formal proofs of the
first three rest, in turn, on the platform's formal proofs of
the generalised and extended Riemann hypotheses (Section~\ref{sec:formal}), and so does the formal proof of the
fourth, which was completed on 25 December 2026. It is a proof of a formal statement, not a hand proof of (A23)
(Remark~\ref{rem:A23}).
In particular the infinitude of rigid Carmichael numbers of order two, for which Howe gave only a
heuristic, and the question of McIntosh and Dipra (infinitude of super-Carmichael numbers) are answered
here only under (A11), and we do not call them settled. (The infinitude of Carmichael numbers of order
two, without rigidity, is Shunia's Corollary~1.3, on his inputs.) Guy \cite[A13, p.~51]{Guy} writes that Alford,
Granville and Pomerance proved that there are infinitely many Carmichael numbers $n$ with $p^2-1\mid n-1$ for every
$p\mid n$ (these are the rigid Carmichael numbers of order two); no reference is attached to the sentence, we found no
such statement in Alford, Granville and Pomerance's Annals paper \cite{AGP} (their remark on p.~708 concerns $p-a\mid n-1$ for one fixed $a$), and Howe
\cite[p.~1712]{How} writes that he has been unable to adapt their argument to higher-order Carmichael numbers. We therefore do not count it as a
result. (The case $p+1\mid n-1$ alone is Zheng's \cite{Zhe}.)

\subsection{What is due to whom}\label{ss:credit}

Carmichael numbers of order $m$, rigid numbers and the criterion Theorem~\ref{thm:howe} are Howe's
\cite{How}; Pinch's rigid number in Proposition~\ref{prop:examples} is recorded by Howe
\cite[p.~1712]{How}. Super-Carmichael numbers, the congruence $N\equiv1\pmod{12}$ for them, and the
super-Carmichael number $41\cdot53\cdot79\cdot103\cdot239\cdot271\cdot509$ (listed by McIntosh
\cite[Section~3]{McI}, who attributes the first three numbers of his list to Pinch) are McIntosh's. The
bound $p\ge5$ and the residues modulo $12$ of a Williams number and its prime factors
(Proposition~\ref{prop:basic}(b)) are due to McIntosh and Dipra \cite[Section~2]{MD}, and are also in
Shunia's proof of his Proposition~B.1 \cite{Shu}. The divisibility $(p^2-1)/2\mid n/p-1$, which is
equivalent to Lemma~\ref{lem:residues}(a), is McIntosh and Dipra's (2.1) \cite[Section~2]{MD}; the two
residues of Lemma~\ref{lem:residues} are in Shunia \cite[Section~1 and proof of Proposition~B.1]{Shu}:
``those two reductions recover only $(p^2-1)/2\mid n-p$''. The $2$-adic type rule
(Proposition~\ref{prop:typerule}) is Shunia's Proposition~B.1, whose second sentence also gives the odd
number of prime factors in Theorem~\ref{thm:patterns}(e) (which also follows from McIntosh and Dipra's
remark \cite[Section~2]{MD} that all prime factors are $\equiv1\pmod{12}$ when their number is even) and
whose proof gives
the $2$-adic content of Theorem~\ref{thm:classif}(c). The direction ``S-number $\Rightarrow$ order two'' of
Theorem~\ref{thm:classif}(a) is in Shunia's Corollary~1.3 for his integers. Theorem~\ref{thm:classif}(a) is, through
Proposition~\ref{prop:typerule}, M\"uller's Theorem~4.2 \cite{Mu1}: for a Williams number (a strong $1$-Dickson
pseudoprime of type~II in the terms of \cite{Mu1}) the superstrong property, that is order two, holds if and only if
$v_2(p-1)=v_2(n-1)$ and $v_2(p+1)=v_2(n+1)$ at every $p\mid n$, and its proof passes through $p^2-1\mid n-p$.
The characterisation of
Theorem~\ref{thm:quadorders} is Bae, Hu and Sha's Theorem~3.2 \cite{BHS} for quadratic fields, written for
quadratic polynomials; they attribute related statements to Steele, whose paper we have not read. Howe
\cite[p.~1711]{How} remarks that a Carmichael number of order $m$ satisfies $\tr(\alpha^n)\equiv
\tr(\alpha)\pmod n$ for algebraic integers of degree at most $m$ and passes the Frobenius step of Grantham's
test; Theorems~\ref{thm:matrix} and~\ref{thm:trace} are a matrix form of that remark together with its
converse at $m=2$. In Lucas form ($n$ odd and $Q$ prime to $n$) the converse at $m=2$ is M\"uller's
characterisation of superstrong Dickson pseudoprimes \cite[p.~251]{Mu1} (Section~\ref{sec:matrix}). The congruence of Theorem~\ref{thm:frobinert} is the hypothesis of Grantham's
Theorem~7.1 \cite{Gra}. For Shunia's integers the congruence $z^n\equiv\bar z\pmod{n\Z[i]}$ (the case
$D=-4$), and for those of his Theorem~1.5 the congruence $(1+\sqrt5)^n\equiv1-\sqrt5\pmod{n}$ in
$\Z[\sqrt5]$, are proved in a revision of his paper \cite{Shu2} that is not the version cited elsewhere
here. The counts are
obtained from Shunia's theorems and construction; the assembly of Proposition~\ref{prop:assembly}
and the count of Lemma~\ref{lem:count} follow his Sections~6.5 and~6.6, with Lemma~\ref{lem:discard} his
Lemma~4.2. What we add to his construction is the target $1$ in place of $-1$ (no root prime in the
product) for rigid numbers, and the other $2$-adic class of the root for Williams numbers of mixed type.

We have not found in the literature: Theorems~\ref{thm:patterns}(b)--(d) and~\ref{thm:classif}(b); the conditional counts
(G) and (H), and the formulations (E) and (F) (for every quadratic of one discriminant at once, with the
Jacobi symbols; the cases $D=-4$ and $D=5$ of (F) are in \cite{Shu2}, its congruence is implicit in
\cite[Corollary~1.3]{Shu}, and (E) follows at once from that corollary and Proposition~\ref{prop:incl}(d));
in particular any statement, conditional or not, that there are infinitely many rigid Carmichael
numbers of order two over $\Z$, infinitely many super-Carmichael numbers, or that a Williams number that is not
a Carmichael number of order two exists. The search behind this sentence was limited: a literature check made on 24 December 2026 by a model session, consisting of the
papers cited here, generic searches of arXiv (recent listings in number theory and keyword queries), of the Hexagon preprint
server (every record from 15 to 24 December 2026, filtered by keywords in titles, abstracts and tags) and
of the web, and the works that one citation index lists as citing Howe \cite{How} and Fiori and Shallue
\cite{FS}. The citing works of Bae, Hu and Sha could not be retrieved, Steele's paper was not read, and a
result stated only inside a proof would not have been found. It is not a systematic review of the
literature. Several of the results above are short consequences of the statements of \cite{How},
\cite{BHS}, \cite{Gra} and \cite{Shu}.

\subsection{Plan of the paper}

Section~\ref{sec:elem} gives definitions and the elementary structure, Section~\ref{sec:types} the
$2$-adic types and the classification of Williams numbers of order two, Section~\ref{sec:matrix} the matrix
form, Section~\ref{sec:quad} quadratic rings and the Frobenius congruence, Section~\ref{sec:counts} the
counts from Shunia's statements, Section~\ref{sec:assembly} the counts from his construction, and
Section~\ref{sec:formal} the formal verification. The numerical and local claims of the text are checked by the
PARI/GP script \texttt{checks.gp} (PARI/GP 2.19.1), which accompanies this paper together with its output
\texttt{checks.log}; it has ten groups, of which Groups 1, 2 and 4 to 8 are cited below.

\subsection*{Notation} The letters $p,q,r,\ell$ denote primes unless said otherwise. $\omega(n)$ is the
number of distinct prime factors of $n$. $v_2$ is the $2$-adic valuation. For a polynomial
$f\in\Z[x]$ and a prime $p$, $\bar f$ is its reduction modulo $p$. $\jac{D}{n}$ is the Jacobi symbol, for
odd positive $n$. $\ch_A$ is the characteristic polynomial of a square matrix $A$. For a finite set $U$ of
integers, $\prod U$ is the product of its elements ($\prod\emptyset=1$). ``For all large $T$'' means ``for
all $T\ge T_0$'' for some $T_0$.

\section{Definitions and elementary structure}\label{sec:elem}

\begin{definition}\label{def:main}
Let $n>1$ be a squarefree integer that is not prime.
\begin{enumerate}[label=(\roman*)]
\item $n$ is a \emph{Williams number} if it is odd and \eqref{eq:williams} holds.
\item $n$ is an \emph{S-number} if \eqref{eq:S} holds.
\item $n$ is \emph{rigid of order two} if $p^2-1\mid n-1$ for every prime $p\mid n$.
\item $n$ is \emph{super-Carmichael} if $p-1\mid n-1$ and $p+1\mid n-1$ for every prime $p\mid n$.
\item $n$ is a \emph{Q2-number} if $p^2-1\mid n^2-1$ for every prime $p\mid n$.
\item For integers $e_1,e_2$, $n$ has the \emph{sign pattern} $(e_1,e_2)$ if $p-1\mid n-e_1$ and
$p+1\mid n-e_2$ (divisibility in $\Z$) for every prime $p\mid n$.
\end{enumerate}
$n$ is a \emph{Carmichael number} if $a^n\equiv a\pmod n$ for every integer $a$.
\end{definition}

Oddness is not required in (ii)--(vi); it is a consequence in (ii)--(v), and in (vi) when
$e_1,e_2\in\{1,-1\}$ (Propositions~\ref{prop:basic},
\ref{prop:snum}, \ref{prop:incl}, \ref{prop:signs}), and it is part of (i) only to agree with \cite{Shu}.
Korselt's criterion \cite{Kor} says that a squarefree composite $n$ with $p-1\mid n-1$ at every prime
factor is a Carmichael number; we use only this direction, whose proof is one line ($a^{n}\equiv a\pmod p$
for $p\mid a$, and $a^{n}=a\cdot(a^{p-1})^{(n-1)/(p-1)}\equiv a$ otherwise), and the fact that a
Carmichael number is squarefree (if $p^2\mid n$, then $p^n\equiv p\pmod{p^2}$ fails for $n\ge2$).

\begin{definition}[Howe \cite{How}]\label{def:howe}
A \emph{Carmichael number of order $m$} is a positive composite integer $n$ such that $x\mapsto x^n$ is an
endomorphism of every commutative unital $\Z/n\Z$-algebra that can be generated as a $\Z/n\Z$-module by
$m$ elements.
\end{definition}

\begin{theorem}[Howe {\cite[Theorem~1]{How}}]\label{thm:howe}
Let $m,n$ be positive integers with $n$ composite. Then $n$ is a Carmichael number of order $m$ if and only
if $n$ is squarefree and for every prime $p\mid n$ and every $1\le r\le m$ there is $i\ge0$ with $n\equiv
p^{i}\pmod{p^r-1}$.
\end{theorem}

At $m=2$, since $p^2\equiv1\pmod{p^2-1}$, the condition at $r=2$ reads $n\equiv1$ or $n\equiv p
\pmod{p^2-1}$, and it implies the condition at $r=1$. In particular a rigid number of order two in the
sense of Definition~\ref{def:main}(iii) is exactly a rigid Carmichael number of order two in Howe's sense.

\begin{proposition}\label{prop:basic}
\begin{enumerate}[label=(\alph*)]
\item Let $n>1$ be squarefree, not prime, with \eqref{eq:williams}. Then $n$ is odd, so it is a Williams
number.
\item Let $n$ be a Williams number. Then $3\nmid n$, and every prime $p\mid n$ satisfies $p\ge5$ and
$p\equiv n\pmod{12}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) If $n$ were even, then $n=2m$ with $m>1$ odd (as $n$ is squarefree and not prime), so an odd prime
$q\mid n$ exists, and the even number $q-1$ would divide the odd number $n-1$.
(b) If $3\mid n$, then $n=3m$ with $m>1$ odd and prime to $3$, so a prime $q\ge5$ divides $n$; as
$3\mid q^2-1$, $3$ divides $q-1$ or $q+1$, hence $n-1$ or $n+1$, which contradicts $3\mid n$. So every
prime factor is at least $5$. For such $p$, $4$ divides $p-1$ or $p+1$, and accordingly $n\equiv1\equiv p$
or $n\equiv-1\equiv p\pmod 4$; likewise $3$ divides $p-1$ or $p+1$, and $n\equiv p\pmod 3$. Hence
$n\equiv p\pmod{12}$.
\end{proof}

\begin{lemma}[two residues]\label{lem:residues}
Let $n\ge1$ and let $p\mid n$ be an odd prime with $p-1\mid n-1$ and $p+1\mid n+1$. Then
\begin{enumerate}[label=(\alph*)]
\item $(p^2-1)/2\mid n-p$;
\item $p^2-1\mid n-p$ if and only if $n\bmod (p^2-1)=p$ (we say $p$ is of \emph{type S});
\item $p^2-1\nmid n-p$ if and only if $n\bmod(p^2-1)=p+(p^2-1)/2$ (\emph{type T}).
\end{enumerate}
\end{lemma}

\begin{proof}
Since $p\equiv1\pmod{p-1}$ and $p\equiv-1\pmod{p+1}$, both $p-1$ and $p+1$ divide $n-p\ge0$; their
greatest common divisor is $2$, so their least common multiple $L=(p^2-1)/2$ divides $n-p$. As $p\ge3$,
$p<p+L<2L=p^2-1$. If $2L\mid n-p$, the remainder of $n$ modulo $2L$ is $p$; otherwise $n-p\equiv L
\pmod{2L}$ and the remainder is $p+L$. The two cases exclude each other.
\end{proof}

The lemma does not assume $n$ squarefree or composite; for instance $(n,p)=(65,5)$ is of type~T
($65\equiv17=5+12\pmod{24}$), while $(125,5)$ and $(679,7)=(7\cdot97,7)$ are of type~S
(\texttt{checks.gp}, Group~2).

\begin{proposition}\label{prop:snum}
Let $n$ be an S-number. Then $n$ is a Williams number, a Carmichael number, a Carmichael number of order two
and a Q2-number, and $\omega(n)$ is odd.
\end{proposition}

\begin{proof}
If $n$ were even, an odd prime $q\mid n$ would exist (as in Proposition~\ref{prop:basic}(a)), and the even
number $q^2-1$ would divide the odd number $n-q$. So $n$ is odd. For $p\mid n$, $p-1$ and $p+1$ divide
$p^2-1\mid n-p$, hence $p-1\mid (n-p)+(p-1)=n-1$ and $p+1\mid(n-p)+(p+1)=n+1$: $n$ is a Williams number,
and a Carmichael number by Korselt's criterion. As $n\equiv p^1\pmod{p^2-1}$, Theorem~\ref{thm:howe} gives
order two, and $n^2\equiv p^2\equiv1\pmod{p^2-1}$ gives Q2.

For the parity, let $s\in\{1,-1\}$ with $n\equiv s\pmod 4$. By Proposition~\ref{prop:basic}(b) every prime
$p\mid n$ has $p\equiv s\pmod4$, so $v_2(p+s)=1$ and $v_2(p^2-1)=e_p+1$ with $e_p:=v_2(p-s)\ge2$. Since
$2^{e_p+1}\mid n-p$ and $v_2(p-s)=e_p$, the identity $n-s=(n-p)+(p-s)$ gives $v_2(n-s)=e_p$ (note
$n\ne s$). So all $e_p$ equal $f:=v_2(n-s)$, and $x_p:=sp\equiv1+2^{f}\pmod{2^{f+1}}$ for every $p$. Let
$k=\omega(n)$. Then $\prod_p x_p=s^kn$. Modulo $4$ each $x_p\equiv1$ and $n\equiv s$, so $s^{k+1}\equiv1
\pmod 4$, that is $s^k=s$. Modulo $2^{f+1}$, $(1+2^f)^2\equiv1$, so $sn=\prod_px_p\equiv1+k2^f$, while
$v_2(sn-1)=v_2(n-s)=f$ gives $sn\equiv1+2^f$. Hence $k$ is odd.
\end{proof}

\begin{proposition}\label{prop:incl}
\begin{enumerate}[label=(\alph*)]
\item A rigid number of order two is super-Carmichael, a Carmichael number, a Carmichael number of order
two, odd, and a Q2-number.
\item A super-Carmichael number is a Carmichael number, odd, and $\equiv1\pmod{12}$.
\item A Williams number is a Q2-number.
\item A Carmichael number of order two is a Q2-number.
\item A Q2-number $n$ is odd, and $\gcd(n,p^2-1)=1$ for every prime $p\mid n$.
\item No Williams number is super-Carmichael.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $w$ be rigid of order two and $p\mid w$. Then $p-1$ and $p+1$ divide $p^2-1\mid w-1$, which gives super-Carmichael and, by Korselt, Carmichael;
$w\equiv p^0$ modulo $p-1$ and $p^2-1$ gives order two by Theorem~\ref{thm:howe}; $w^2\equiv1$ gives Q2. If
$w$ were even, an odd prime $q\mid w$ would give an even $q^2-1$ dividing the odd $w-1$.
(b) Carmichael by Korselt. If $N$ were even, an odd prime $q\mid N$ would give $q-1\mid N-1$ odd. So every
$p\mid N$ is odd, $4$ divides $p-1$ or $p+1$, both of which divide $N-1$: $N\equiv1\pmod4$. If $3\mid N$,
some prime $q\ge5$ divides $N$ (as in Proposition~\ref{prop:basic}(b)), and $3\mid q\pm1\mid N-1$, a
contradiction; so $3\nmid N$, some prime $q\ge5$ divides $N$, and $3\mid N-1$.
(c) $(p-1)(p+1)\mid(n-1)(n+1)$.
(d) By Theorem~\ref{thm:howe}, $n$ is squarefree and $n\equiv p^{i}\pmod{p^2-1}$, so $n^2\equiv
p^{2i}\equiv1$.
(e) If $n$ were even, an odd prime $q\mid n$ would give an even $q^2-1$ dividing the odd $n^2-1$. A prime
dividing $n$ and $p^2-1$ would divide $n^2-1$ and $n^2$.
(f) At any prime $p\mid n$, $p+1$ would divide $n+1$ and $n-1$, hence $2$; impossible.
\end{proof}

\begin{proposition}[separating examples]\label{prop:examples}
\begin{enumerate}[label=(\alph*)]
\item $8569=11\cdot19\cdot41$ is a Q2-number and not a Carmichael number.
\item $N=582920080863121=41\cdot53\cdot79\cdot103\cdot239\cdot271\cdot509$ is super-Carmichael and not
rigid of order two.
\item $w=443372888629441=17\cdot31\cdot41\cdot43\cdot89\cdot97\cdot167\cdot331$ is rigid of order two.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $8569^2-1=73427760$ is divisible by $11^2-1=120$, $19^2-1=360$ and $41^2-1=1680$; but $10\nmid8568$,
and indeed $2^{8569}\equiv2^{9}\equiv6\not\equiv2\pmod{11}$. (b) $p-1$ and $p+1$ divide $N-1$ for each of
the seven primes, while $N-1\equiv3120\pmod{79^2-1=6240}$ (also $239^2-1$ and $271^2-1$ do not divide
$N-1$). (c) $p^2-1\mid w-1$ for each of the eight primes. All of this is verified in \texttt{checks.gp},
Group~1.
\end{proof}

So Q2 does not imply Carmichael (and $8569$ is neither a Williams number nor of order two), and
super-Carmichael does not imply rigid (by Theorem~\ref{thm:howe}, $N$ is not even of order two). An S-number
is never rigid, since $n\equiv p\not\equiv1\pmod{p^2-1}$.

\begin{proposition}[sign patterns]\label{prop:signs}
Let $n>1$ be squarefree and not prime.
\begin{enumerate}[label=(\alph*)]
\item $n$ has the sign pattern $(1,-1)$ if and only if it is a Williams number.
\item $n$ has the sign pattern $(1,1)$ if and only if it is super-Carmichael.
\item If $n$ has the sign pattern $(-1,1)$, then $n$ is odd, $n\equiv1\pmod{12}$, $\omega(n)$ is even, and
every prime $p\mid n$ has $p\equiv11\pmod{12}$.
\item If $n$ has the sign pattern $(-1,-1)$, then $n$ is odd and $n\equiv11\pmod{12}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (b): divisibility of non-negative integers is the same in $\Z$ and in $\mathbb N$, and oddness in
(a) is Proposition~\ref{prop:basic}(a). In (c) and (d), if $n$ were even an odd prime $q\mid n$ would give
an even $q-1$ dividing the odd $n+1$; so all $p\mid n$ are odd. If $3\mid n$, a prime $q\ge5$ divides $n$
and $3\mid q\pm1$, which divides $n+1$ or $n-1$; this contradicts $3\mid n$. So $3\nmid n$ and all $p\ge5$.
(c) If $4\mid p-1$ then $4\mid n+1$; if $4\mid p+1$ then $4\mid n-1$. So all $p$ lie in one class modulo
$4$. If all $p\equiv1\pmod4$, then $n\equiv1$ and $n\equiv3\pmod 4$, which is absurd; so all
$p\equiv3\pmod4$, $n\equiv1\pmod4$, and $n\equiv(-1)^{\omega(n)}\pmod4$ makes $\omega(n)$ even. In the same
way, $3\mid p-1$ gives $n\equiv-1$ and $3\mid p+1$ gives $n\equiv1\pmod 3$; all $p\equiv1\pmod3$ would give
$n\equiv1$ and $n\equiv-1$; so all $p\equiv2\pmod3$ and $n\equiv1\pmod 3$.
(d) $4$ divides $p-1$ or $p+1$, both of which divide $n+1$: $n\equiv3\pmod4$; and $3\mid p\pm1\mid n+1$
for any prime $p\ge5$ dividing $n$: $n\equiv2\pmod3$.
\end{proof}

In (d) nothing is claimed about the individual primes, and both parities of $\omega(n)$ are locally
possible: \texttt{checks.gp}, Group~4, finds multisets of unit classes modulo $48$ of both lengths that
satisfy the $(-1,-1)$ conditions modulo $48$. Nothing in this paper bears on the existence of integers
with the patterns $(-1,1)$ or $(-1,-1)$. Integers with the pattern $(-1,-1)$ exist: M\"uller \cite[Table~3]{Mu1} lists
three, with $13$, $13$ and $14$ prime factors (the strong $1$-Dickson pseudoprimes of type~III of \cite{Mu1}).

\section{Two-adic types and the classification at order two}\label{sec:types}

For a Williams number $n$ let $s=s(n)\in\{1,-1\}$ with $n\equiv s\pmod4$, and put
\[
e_p:=v_2(p-s)\quad(p\mid n),\qquad f:=v_2(n-s).
\]
By Proposition~\ref{prop:basic}(b), $p\equiv s\pmod 4$ for every $p\mid n$, so $e_p\ge2$ and $v_2(p+s)=1$;
also $n\ne s$, so $f$ is finite.

\begin{proposition}[Shunia {\cite[Proposition~B.1]{Shu}}]\label{prop:typerule}
Let $n$ be a Williams number and $p\mid n$, and put $k_p=(n-s)/(p-s)$. Then $k_p$ is an integer and
\[
p^2-1\mid n-p\iff k_p\text{ is odd}\iff e_p=f.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:residues}(a), $(p^2-1)/2=(p-s)\cdot(p+s)/2\mid n-p$, so $p-s\mid n-p$, $p-s\mid n-s$, and
$n-p=(p-s)(k_p-1)$. The odd parts of $p^2-1$ and $(p^2-1)/2$ agree, and $v_2(p^2-1)=e_p+1$; so $p^2-1\mid
n-p$ if and only if $2^{e_p+1}\mid(p-s)(k_p-1)$, that is, $k_p$ odd. Finally $n-s=(p-s)k_p$, so $k_p$ is odd
if and only if $f=e_p$.
\end{proof}

\begin{theorem}[type patterns]\label{thm:patterns}
Let $n$ be a Williams number, $k=\omega(n)$.
\begin{enumerate}[label=(\alph*)]
\item $2\le e_p\le f$ for every $p\mid n$.
\item If $p\mid n$ is of type S, then for every $q\mid n$: $e_q\le e_p$, and $q$ is of type S if and only
if $e_q=e_p$.
\item If all $e_p$ are equal, then every prime factor is of type S if and only if $k$ is odd, and every
prime factor is of type T if and only if $k$ is even.
\item If $e_0\in\mathbb N$ satisfies $e_0\le e_p$ for all $p\mid n$ and $e_0<e_q$ for some $q\mid n$, then
the number of $p\mid n$ with $e_p=e_0$ is even.
\item If $n\equiv3\pmod4$ or $n\equiv2\pmod3$, then $k$ is odd.
\end{enumerate}
\end{theorem}

So the primes of type~S are either none or exactly those of the highest level, and when the levels differ
the lowest level is occupied an even number of times.

\begin{proof}
(a) $p-s\mid n-s\ne0$. (b) By Proposition~\ref{prop:typerule}, $e_p=f\ge e_q$, and $q$ is of type S iff
$e_q=f=e_p$. For (c)--(e) put $x_p=sp$; then $x_p\equiv1\pmod 4$, $x_p\equiv1+2^{e_p}\pmod{2^{e_p+1}}$ and
$\prod_px_p=s^kn$. Modulo $4$, $s^{k+1}\equiv1$, so $s^k=s$ and $\prod_px_p=sn$; and $v_2(sn-1)=f$.
(c) Let all $e_p=e$. Modulo $2^{e+1}$, $sn=\prod_px_p\equiv(1+2^e)^k\equiv1+k2^e$, since $(1+2^e)^2\equiv1$.
So $f=e$ if $k$ is odd and $f>e$ if $k$ is even. By Proposition~\ref{prop:typerule} all primes are of type S
in the first case and all of type T in the second, and $k\ge2$ so neither statement is empty.
(d) If $e_0\le1$ no prime has level $e_0$ and the count is $0$. Otherwise $f\ge e_q\ge e_0+1$ by (a), so
$sn\equiv1\pmod{2^{e_0+1}}$; modulo $2^{e_0+1}$ the $x_p$ with $e_p>e_0$ are $\equiv1$ and the $c$ others are
$\equiv1+2^{e_0}$, so $1\equiv sn\equiv1+c2^{e_0}$ and $c$ is even.
(e) If $s=-1$, $s^k=s$ forces $k$ odd. If $n\equiv2\pmod3$, every $p\equiv2\pmod 3$ by
Proposition~\ref{prop:basic}(b), and $2^k\equiv2\pmod 3$ forces $k$ odd.
\end{proof}

\begin{theorem}[order two]\label{thm:classif}
Let $n$ be a Williams number.
\begin{enumerate}[label=(\alph*)]
\item $n$ is a Carmichael number of order two if and only if every prime factor is of type S, that is, if
and only if $n$ is an S-number.
\item If $\omega(n)$ is even, $n$ is not a Carmichael number of order two.
\item If $n\equiv3$ or $5\pmod 8$, $n$ is a Carmichael number of order two.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By Theorem~\ref{thm:howe} and the remark after it, $n$ is of order two iff $n\equiv1$ or $n\equiv
p\pmod{p^2-1}$ at every $p\mid n$. $n\equiv1\pmod{p^2-1}$ is impossible: it would give $p+1\mid n-1$, and
with $p+1\mid n+1$ also $p+1\mid2$. So the condition is $n\equiv p\pmod{p^2-1}$ at every $p$.
(b) If $n$ were of order two it would be an S-number by (a), and $\omega(n)$ would be odd by
Proposition~\ref{prop:snum}.
(c) For $n\equiv3\pmod8$, $s=-1$ and $n+1\equiv4\pmod8$; for $n\equiv5\pmod 8$, $s=1$ and $n-1\equiv4
\pmod8$. In both cases $f=2$, so $e_p=2=f$ for every $p$ by Theorem~\ref{thm:patterns}(a), and every prime
is of type S by Proposition~\ref{prop:typerule}; apply (a).
\end{proof}

By Theorem~\ref{thm:classif}(c), since a Williams number is odd, a Williams number that is not of order two is
$\equiv\pm1\pmod8$. Since no Williams number is known, none of Theorems~\ref{thm:patterns}
and~\ref{thm:classif} can be tested on an instance; \texttt{checks.gp}, Group~5, checks
Proposition~\ref{prop:typerule} and Theorems~\ref{thm:patterns}(a)--(d), \ref{thm:classif}(c) on all
tuples of odd residues modulo $2^7$ (up to four of them, with levels at most $5$) that satisfy the $2$-adic
part of \eqref{eq:williams}. Whether every Williams number is a Carmichael number of order two remains
open; Corollary~\ref{cor:notorder2} answers no under (A23), which is not established by hand
(Section~\ref{sec:formal} for its formal statement).

\section{The matrix form of order two}\label{sec:matrix}

\begin{theorem}\label{thm:matrix}
Let $n\ge2$. Then $\ch_{A^n}\equiv\ch_A\pmod n$ (coefficientwise) for every $A\in M_2(\Z)$ if and only if
$n$ is prime or a Carmichael number of order two.
\end{theorem}

\begin{theorem}\label{thm:trace}
Let $n\ge2$. Then $\tr(A^n)\equiv\tr(A)\pmod n$ for every $A\in M_2(\Z)$ if and only if $n$ is prime or a
Carmichael number of order two.
\end{theorem}

Since $\ch_B=x^2-\tr(B)x+\det B$, the condition of Theorem~\ref{thm:matrix} implies that of
Theorem~\ref{thm:trace}; so both theorems follow from Lemmas~\ref{lem:tracenec} and~\ref{lem:suff} below.
The weaker condition $A^n\equiv A$ is not equivalent: it fails at every prime $n$ for $A=\left(
\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$. \texttt{checks.gp}, Group~6, confirms both theorems
for every $A\in M_2(\Z/n\Z)$ and $2\le n\le21$.

The prime case of these two theorems is classical: for a prime $p$ and every integral square matrix $A$,
$\tr(A^p)\equiv\tr(A)\pmod p$ (the case $m=1$ of \cite[Theorem~3.2]{MP}, which is the congruence that Arnold
conjectured in a stronger form for prime powers; the authors cite earlier papers, some from the 1920s), and for
$A\in M_2(\Z)$ also $\det(A^p)=(\det A)^p\equiv\det A\pmod p$. The matrix form here is not to be confused with
the Carmichael numbers for $\mathrm{GL}(m)$ of Karolinsky and Seliutin \cite{KS}, a different notion: a composite
$n$ is $m$-Carmichael there if $A^{K_m(n)}=I$ for every $A\in\mathrm{GL}(m,\Z/n\Z)$, where $K_m(n)$ extends to all
$n$ the exponent of $\mathrm{GL}(m,\F_p)$.

At size two, $\tr(A^n)$ is the Lucas sequence $V_n(P,Q)$ with $P=\tr A$ and $Q=\det A$, and every pair
$(P,Q)$ occurs (for a companion matrix), so the condition of Theorem~\ref{thm:trace} is that $n$ pass the test
$V_n(P,Q)\equiv P\pmod n$ for all integers $P$ and $Q$. The composite integers that pass it have been
characterised before. M\"uller \cite[Definition~2.1]{Mu1} calls an odd composite $n$ with $V_n(P,Q)\equiv P\pmod n$ for
all integers $P$ and a fixed $Q$ prime to $n$ a \emph{strong $Q$-Dickson pseudoprime}, and, after W.~B. M\"uller and
Oswald \cite[ref.~38]{Mu1}, a \emph{superstrong Dickson pseudoprime} if this holds for every $Q$ prime to $n$. The
remark on p.~251 of \cite{Mu1} states, as a consequence of a characterisation of strong $Q$-Dickson pseudoprimes that it
bases on Kowol (Proposition~2.3 and ref.~19 there), that $n$ is a superstrong Dickson pseudoprime if and only if $n$ is
squarefree and $n\equiv1$ or $n\equiv p\pmod{p^2-1}$ for every prime $p\mid n$. (We have not read the papers of Kowol
and of W.~B. M\"uller and Oswald.) By Theorem~\ref{thm:howe}, the superstrong Dickson pseudoprimes are therefore exactly
the Carmichael numbers of order two, and Theorem~\ref{thm:trace} is M\"uller's statement written for matrices: the
restrictions to odd $n$ and to $Q$ prime to $n$ change nothing, by Lemma~\ref{lem:suff} and since a Carmichael number of
order two is odd. Neither \cite{Mu1} nor \cite{Mu2} mentions Carmichael numbers of order two, which they precede, and we
have not seen the identification stated elsewhere; the characteristic-polynomial form (Theorem~\ref{thm:matrix}) and
the proof below from Howe's criterion are not in \cite{Mu1,Mu2}. M\"uller gives Pinch's number $443372888629441$ of
Proposition~\ref{prop:examples}(c) as the least composite integer that passes the test \cite[Abstract and
p.~252]{Mu1}; and the test on the other Lucas sequence has no composite exceptions: no composite $n$ satisfies
$U_{n-(D/n)}(P,Q)\equiv0\pmod n$ for all $P$ and $Q$ with $\gcd(n,2QD)=1$, where $D=P^2-4Q$ \cite[Corollary~2.2]{Mu2}.
The case
$\det A=1$ is the test $T_n(a)\equiv a\pmod n$ for the Chebyshev polynomials of the first kind: Jacobs, Rayes
and Trevisan \cite[Theorem~3]{JRT} characterise the odd squarefree $n$ that pass it ($n\equiv\pm1$ modulo $p-1$
and modulo $p+1$ for every prime $p\mid n$, the signs independent), and observe \cite[Corollary~2]{JRT} that
Carmichael numbers of order two pass it.

\begin{lemma}[local necessity]\label{lem:localnec}
Let $p$ be prime and $n\ge1$. If $\tr(M^n)=\tr(M)$ for every $M\in M_2(\F_p)$, then $n\equiv p^{i}\pmod
{p^2-1}$ for some $i\in\{0,1\}$.
\end{lemma}

\begin{proof}
For $a\in\F_p$, $M=\operatorname{diag}(a,0)$ gives $a^n=a$. Hence also $\det(M^n)=(\det M)^n=\det M$ for
every $M$, so $\ch_{M^n}=\ch_M$. Let $\gamma$ generate $\F_{p^2}^\times$; it has order $p^2-1>p-1$, so
$\gamma\notin\F_p$ and its minimal polynomial $x^2-bx+c$ over $\F_p$ has the distinct roots $\gamma,
\gamma^p$. Let $M$ be its companion matrix. Over $\F_{p^2}$, $M$ is diagonalisable with eigenvalues
$\gamma,\gamma^p$, so $M^n$ has eigenvalues $\gamma^n,\gamma^{pn}$. From $\ch_{M^n}=\ch_M$ we get
$\{\gamma^n,\gamma^{pn}\}=\{\gamma,\gamma^p\}$, so $\gamma^n=\gamma$ or $\gamma^n=\gamma^p$, that is
$n\equiv1$ or $n\equiv p\pmod{p^2-1}$.
\end{proof}

\begin{lemma}[local sufficiency]\label{lem:localfrob}
Let $p$ be prime, $n\ge1$, and suppose $n\equiv p^{i}\pmod{p^2-1}$ for some $i\ge0$. Then
$\ch_{M^n}=\ch_M$ for every $M\in M_2(\F_p)$.
\end{lemma}

\begin{proof}
The roots $\lambda,\mu$ of $\ch_M$ lie in $\F_{p^2}$, and over $\F_{p^2}$, $M$ is conjugate to an upper
triangular matrix with diagonal $(\lambda,\mu)$; so $\ch_{M^n}=(x-\lambda^n)(x-\mu^n)$. Let
$\sigma(y)=y^p$. For $y\in\F_{p^2}^\times$, $y^{p^2-1}=1$ gives $y^n=y^{p^{i}}=\sigma^{i}(y)$; for $y=0$
both sides vanish ($n\ge1$). Since $\ch_M$ has coefficients in $\F_p$, applying $\sigma^{i}$ to the
coefficients of $(x-\lambda)(x-\mu)$ gives $(x-\sigma^i\lambda)(x-\sigma^i\mu)=\ch_M$. Hence
$\ch_{M^n}=\ch_M$.
\end{proof}

\begin{lemma}\label{lem:tracenec}
Let $n\ge2$ with $\tr(A^n)\equiv\tr(A)\pmod n$ for every $A\in M_2(\Z)$. Then $n$ is prime or a Carmichael
number of order two.
\end{lemma}

\begin{proof}
With $A=\operatorname{diag}(a,0)$, $a^n\equiv a\pmod n$ for every integer $a$; so $n$ is squarefree (take
$a=p$ for $p^2\mid n$). Suppose $n$ is not prime and let $p\mid n$. Every $M\in M_2(\F_p)$ is the reduction
of some $A\in M_2(\Z)$, and reduction commutes with powers and traces, so Lemma~\ref{lem:localnec} gives
$n\equiv p^{i}\pmod{p^2-1}$, and then also modulo $p-1$. By Theorem~\ref{thm:howe}, $n$ is a Carmichael
number of order two.
\end{proof}

\begin{lemma}\label{lem:suff}
Let $n\ge2$ be prime or a Carmichael number of order two. Then $\ch_{A^n}\equiv\ch_A\pmod n$ for every
$A\in M_2(\Z)$.
\end{lemma}

\begin{proof}
If $n$ is prime, apply Lemma~\ref{lem:localfrob} with $p=n$, $i=1$ to the reduction of $A$. Otherwise $n$
is squarefree and, at each $p\mid n$, $n\equiv p^{i}\pmod{p^2-1}$ for some $i$ (Theorem~\ref{thm:howe});
Lemma~\ref{lem:localfrob} gives the congruence of coefficients modulo each $p\mid n$, hence modulo $n$.
\end{proof}

\section{Quadratic rings and the Frobenius congruence}\label{sec:quad}

For an integer $n\ge2$ and $P,Q\in\Z$ put $f_{P,Q}=x^2-Px+Q$ and $R_{P,Q}(n)=(\Z/n\Z)[x]/(f_{P,Q})$, a free
$\Z/n\Z$-module of rank two. We use repeatedly: \emph{if $n$ is squarefree and $g\in(\Z/n\Z)[x]$, then the
monic $f_{P,Q}$ divides $g$ in $(\Z/n\Z)[x]$ if and only if $\bar f_{P,Q}$ divides $\bar g$ in $\F_p[x]$
for every $p\mid n$}, since the remainder of $g$ on division by the monic $f_{P,Q}$ reduces to the remainder
modulo each $p$, and a polynomial over $\Z/n\Z$ whose coefficients vanish modulo every $p\mid n$ is zero.

\begin{theorem}\label{thm:quadorders}
Let $n>1$ be squarefree and not prime. Then $n$ is a Q2-number if and only if $\alpha^{n^2}=\alpha$ for
every $\alpha\in R_{P,Q}(n)$, for all integers $P,Q$ with $P^2-4Q$ prime to $n$.
\end{theorem}

\begin{proof}
($\Rightarrow$) Let $\alpha$ be the class of $g\in(\Z/n\Z)[x]$ and $p\mid n$. Since $P^2-4Q\not\equiv0
\pmod p$, $\bar f=\bar f_{P,Q}$ has two distinct roots $z_1,z_2$ in an algebraic closure of $\F_p$ (their
difference squared is $P^2-4Q$); they lie in $\F_{p^2}$. For $y\in\F_{p^2}$, $y^{p^2}=y$, and since
$p^2-1\mid n^2-1$ also $y^{n^2}=y$. Hence $\bar g(z_j)^{n^2}=\bar g(z_j)$, so $\bar g^{n^2}-\bar g$ vanishes at
both roots of $\bar f$ and is divisible by it. By the remark above, $f\mid g^{n^2}-g$.
($\Leftarrow$) Let $p\mid n$, $n=pm$ with $\gcd(p,m)=1$. Let $\theta$ generate $\F_{p^2}^\times$; then
$\theta\notin\F_p$, its minimal polynomial over $\F_p$ is $x^2-\bar Px+\bar Q$ with $\bar P=\theta+
\theta^p$, $\bar Q=\theta^{p+1}$, and its discriminant $(\theta-\theta^p)^2$ is non-zero. Choose integers
$P\equiv\bar P$, $Q\equiv\bar Q\pmod p$ and $P\equiv1$, $Q\equiv0\pmod m$. Then $P^2-4Q$ is prime to $p$
and $\equiv1\pmod m$, hence prime to $n$. The hypothesis for $\alpha=x$ gives $f_{P,Q}\mid x^{n^2}-x$, so
$\theta^{n^2}=\theta$ and the order $p^2-1$ of $\theta$ divides $n^2-1$.
\end{proof}

\begin{remark}\label{rem:bhs}
If $f_{P,Q}$ is irreducible over $\Q$ with root $\theta$ and $\gcd(n,P^2-4Q)=1$, then $\Z[\theta]/n\Z[\theta]
\cong R_{P,Q}(n)$, so Theorem~\ref{thm:quadorders} says that $n$ is a Q2-number if and only if it is a
``Carmichael number'' in every such quadratic order, in the sense $\alpha^{|R|}=\alpha$ of Bae, Hu and Sha
\cite[Definition~1.3]{BHS}. (Restricting Theorem~\ref{thm:quadorders} to irreducible $f_{P,Q}$ changes nothing: given
$P,Q$ and a prime $\ell\nmid n$, the Chinese remainder theorem gives $P',Q'$ with $P'\equiv P$, $Q'\equiv Q\pmod n$,
$P'\equiv0\pmod\ell$ and $Q'\equiv\ell\pmod{\ell^2}$; then $f_{P',Q'}$ is Eisenstein at $\ell$, hence irreducible over
$\Q$, while $R_{P',Q'}(n)=R_{P,Q}(n)$ and $P'^2-4Q'\equiv P^2-4Q\pmod n$.) For rings of integers $\mathcal O_L$ of quadratic fields $L$ with
$(n,\operatorname{disc}L)=1$ this is their Theorem~3.2 \cite{BHS} with $K=\Q$, $d=2$: $n\mathcal O_L$ is
Carmichael if and only if $p^{f}-1\mid n^2-1$ for every $p\mid n$, $f$ the residue degree. Theorem~\ref{thm:quadorders}
quantifies over polynomials, reducible ones included. Bae, Hu and Sha write \cite[p.~14]{BHS} that ``it is
conjectured that there are infinitely many rigid Carmichael numbers of order $d$ for any $d\ge2$'', with
their definition $p^i-1\mid n^d-1$, $1\le i\le d$; at $d=2$ this is the Q2 condition.
\end{remark}

\begin{theorem}\label{thm:frobinert}
Let $n$ be an S-number and $P,Q\in\Z$ with $D=P^2-4Q$ satisfying $\jac{D}{p}=-1$ for every prime $p\mid n$.
Then
\begin{enumerate}[label=(\alph*)]
\item $f_{P,Q}$ divides $x^n-(P-x)$ in $(\Z/n\Z)[x]$;
\item $\jac{D}{n}=-1$;
\item $\gcd(n,2QD)=1$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:snum}, $n$ is odd and $\omega(n)$ is odd. Let $p\mid n$; $p$ is odd and $D$ is a
non-residue modulo $p$. Then $\bar f=\bar f_{P,Q}$ has no root in $\F_p$ (a root $z$ would give
$D\equiv(2z-P)^2$), so it is irreducible, with roots $z,z'$ in $\F_{p^2}\setminus\F_p$. Frobenius permutes
the roots and does not fix $z$, so $z^p=z'=P-z$, and likewise $z'^p=z$. Also $z\ne0$ (else $\bar Q=0$ and
$D\equiv P^2$ would be a square). As $n\equiv p\pmod{p^2-1}$ and $z^{p^2-1}=1$, $z^n=z^p=P-z$ and
$z'^n=z'^p=z=P-z'$. So $x^n-(P-x)$ vanishes at the two distinct roots of $\bar f$, and $\bar f$ divides it;
this holds at every $p\mid n$, which gives (a). (b) Since $n$ is squarefree, $\jac Dn=\prod_{p\mid n}\jac
Dp=(-1)^{\omega(n)}=-1$. (c) A prime $r\mid n$ is odd; $r\mid D$ would give $\jac Dr=0$, and $r\mid Q$ would
make $D\equiv P^2$ a square modulo $r$.
\end{proof}

The hypothesis that $n$ is squarefree matters: for $n=27$, $(P,Q)=(1,-1)$ one has $8\mid 27-3$ and
$\jac53=-1$, but $x^{27}\equiv20x+1\not\equiv1-x\pmod{27,\,x^2-x-1}$ (\texttt{checks.gp}, Group~7).

\begin{corollary}\label{cor:grantham}
In the situation of Theorem~\ref{thm:frobinert}, $n$ is a Frobenius pseudoprime with respect to $f_{P,Q}$
in the sense of Grantham \cite[Section~3]{Gra}.
\end{corollary}

\begin{proof}
In Grantham's notation $f(x)=x^2-bx-c$ with $b=P$, $c=-Q$, $\Delta=b^2+4c=D$ and $f(0)=Q$. His
Theorem~7.1 \cite{Gra} states: if $(n,2f(0)\Delta)=1$, $\jac{\Delta}{n}=-1$ and $x^n\equiv b-x
\pmod{n,f(x)}$, then $n$ is a Frobenius probable prime with respect to $f$. Theorem~\ref{thm:frobinert}
gives the three hypotheses, and $n$ is composite.
\end{proof}

Corollary~\ref{cor:grantham} rests on Grantham's published theorem and has no formal counterpart: the
formal statements stop at the congruence of Theorem~\ref{thm:frobinert}.

\begin{lemma}\label{lem:instances}
\begin{enumerate}[label=(\alph*)]
\item For every prime $p\equiv35\pmod{48}$: $\jac{-4}p=\jac8p=\jac{-3}p=\jac{24}p=-1$.
\item Let $r\equiv5\pmod 8$ be prime and $t$ a natural number with $r\mid t^2+1$. Then $\jac rp=-1$ for every
prime $p$ with $p\equiv35\pmod{48}$ and $p\equiv t\pmod r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $p\equiv3\pmod8$ and $p\equiv2\pmod3$. So $\jac{-1}p=-1$, $\jac2p=-1$, $\jac p3=-1$; by reciprocity
$\jac3p=-\jac p3=1$ (both $\equiv3\pmod 4$) and $\jac{-3}p=\jac{-1}p\jac3p=-1$. Then $\jac{-4}p=\jac{-1}p$,
$\jac8p=\jac2p$ and $\jac{24}p=\jac2p\jac3p$ are all $-1$.
(b) As $r\equiv1\pmod4$, $\jac rp=\jac pr=\jac tr$. Since $t^2\equiv-1$, $t\not\equiv0$ and, by Euler's
criterion, $\jac tr\equiv t^{(r-1)/2}=(t^2)^{(r-1)/4}=(-1)^{(r-1)/4}=-1$, as $(r-1)/4$ is odd.
\end{proof}

\section{Counts from Shunia's theorems}\label{sec:counts}

\begin{hypothesis}\label{hyp:W}
\begin{itemize}
\item[(W1)] (the conclusion of \cite[Theorem~1.1]{Shu}) There is $c>0$ such that for all large $T$ at
least $T^c$ squarefree composites $n\le T$ have $p\equiv11\pmod{24}$ and $p^2-1\mid n-p$ for every prime
$p\mid n$.
\item[(W2)] (the conclusion of \cite[Proposition~6.3]{Shu}) There is $c>0$ such that for every odd $m>1$
and every natural number $t$ with $m\mid t^2+1$, for all large $T$ (depending on $m$ and $t$) at least $T^c$ of the integers of (W1)
up to $T$ have every prime factor $p\equiv35\pmod{48}$ and $p\equiv t\pmod m$.
\end{itemize}
\end{hypothesis}

Shunia proves (W1) with $c=4^{-2\cdot10^{15}}$, and (W2) with the same $c$ \cite[Theorem~1.1,
Proposition~6.3]{Shu}, on the inputs described in Section~\ref{ss:rests}.

\begin{theorem}\label{thm:carmq2}
Assume (W1). There is $c>0$ such that for all large $T$ at least $T^c$ integers $n\le T$ are Carmichael
numbers and Q2-numbers.
\end{theorem}

\begin{proof}
The integers of (W1) are S-numbers, hence Carmichael numbers and Q2-numbers by
Proposition~\ref{prop:snum}.
\end{proof}

By Remark~\ref{rem:bhs}, each such $n$ satisfies $\alpha^{n^2}=\alpha$ in every quadratic ring
$R_{P,Q}(n)$ with $P^2-4Q$ prime to $n$; this is Bae, Hu and Sha's conjectured statement at $d=2$, under
(W1). Infinitude alone would also follow from any infinite family of Williams numbers
(Proposition~\ref{prop:incl}(c)), for instance from Ivanov's \cite[Theorem~1]{Iva} if it is correct.

\begin{theorem}\label{thm:frobcount}
Assume (W2). There is $c>0$ such that the following holds for all natural numbers $m,t$ and integers $D$
with $m>1$ odd,
$m\mid t^2+1$, $D\equiv0$ or $1\pmod4$, and $\jac Dp=-1$ for every prime $p\equiv35\pmod{48}$ with
$p\equiv t\pmod m$: for all large $T$ (depending on $m,t,D$) at least $T^c$ integers $n\le T$ are S-numbers
and Carmichael numbers, have $\jac Dp=-1$ for every prime $p\mid n$ and $\jac Dn=-1$, and satisfy
$x^2-Px+Q\mid x^n-(P-x)$ in $(\Z/n\Z)[x]$ for all integers $P,Q$ with $P^2-4Q=D$.
\end{theorem}

\begin{proof}
Take $c$ from (W2). The integers $n$ of (W2) for $(m,t)$ are S-numbers, hence Carmichael numbers
(Proposition~\ref{prop:snum}), and their prime factors lie in the class of the hypothesis on $D$, so
$\jac Dp=-1$ at every $p\mid n$. Theorem~\ref{thm:frobinert} applied to any $(P,Q)$ with $P^2-4Q=D$ gives
the divisibility and $\jac Dn=-1$; such pairs exist, $(0,-D/4)$ or $(1,(1-D)/4)$.
\end{proof}

By Lemma~\ref{lem:instances}, the hypothesis on $D$ holds for $D\in\{-4,8,-3,24\}$ with every admissible
$(m,t)$, and for $D=r$ a prime $\equiv5\pmod 8$ with $m=r$. The classes $p\equiv35\pmod{48}$ split in
$\Q(\sqrt{-2})$, $\Q(\sqrt3)$, $\Q(\sqrt{-6})$ (\texttt{checks.gp}, Group~8), so these fields are not reached,
and the statement of Theorem~\ref{thm:frobcount} prescribes no residue class for the counted $n$: $m$, $t$
and $35\bmod48$ enter only through the hypothesis on $D$. Fiori and Shallue \cite[p.~19]{FS} state as open the existence of
infinitely many Frobenius--Carmichael numbers relative to a quadratic field $K$ with $(n\mid\delta_K)=-1$;
that notion quantifies over all polynomials with roots in $K$, and Theorem~\ref{thm:frobcount} does not give
it.

\begin{corollary}\label{cor:grantham5}
Assume (W2). There is $c>0$ such that for all large $T$ there are at least $T^c$ integers $n\le T$ with $n\equiv2$ or $3\pmod 5$ that
are Frobenius pseudoprimes with respect to $x^2+5x+5$ in the sense of Grantham.
\end{corollary}

\begin{proof}
$x^2+5x+5=f_{-5,5}$ has discriminant $5$. Take $m=5$, $t=2$, $D=5$ in Theorem~\ref{thm:frobcount}; the
hypothesis on $D$ is Lemma~\ref{lem:instances}(b). Corollary~\ref{cor:grantham} applies to each counted $n$,
and $\jac5n=\jac n5=-1$ means $n\equiv2,3\pmod 5$.
\end{proof}

Grantham \cite[Section~8]{Gra} offered a prize for one such number, and Fiori and Shallue
\cite[pp.~2--3]{FS} call these numbers Grantham challenge pseudoprimes and describe the infinitude of
$\mathrm{Frob}_2^-(f)$ as a conjecture. No such number is known, and Corollary~\ref{cor:grantham5} exhibits
none. The same conclusion follows from Shunia's Theorem~1.5, whose prime factors are $\equiv83\pmod{240}$,
that is $\equiv35\pmod{48}$ and $\equiv3\pmod5$ with $3^2\equiv-1\pmod 5$.

\section{Counts from Shunia's construction}\label{sec:assembly}

\subsection{The data}

\begin{definition}\label{def:datum}
Let $C>0$, $X\ge2$ and $\kappa\in\{11,23\}$, and put $\delta_{11}(N)=N$, $\delta_{23}(N)=N/2$. An
\emph{assembly datum of root class $\kappa$ at scale $X$ with constant $C$} consists of a prime $p_0$, with
$M:=p_0^2-1$ and $G:=(\Z/M\Z)^\times$; a finite set $\cP$ of positive integers (the \emph{pool}); a
sequence $p_1,\dots,p_s$ of distinct positive integers (the \emph{correction list}); a function $q$ on
$\{p_1,\dots,p_s\}$; for each $j\le s$ a finite set $\cW_j$ of pairs $(U,V)$ of finite sets of positive
integers; and a subgroup $D\le G$; such that, with $\cB$ the union of all $U\cup V$, $(U,V)\in\cW_j$,
$j\le s$ (the \emph{block primes}), and $d_p:=(p^2-1)/q(p)$:
\begin{enumerate}[label=(D\arabic*)]
\item $|\cP|=\lfloor X^6\rfloor$, $[G:D]\le X^{0.6}$, $\log f\le C\log X$ for $f\in\cP$, and
$\log p_0+\sum_{j\le s}\log p_j+\sum_{r\in\cB}\log r\le CX^3\log X$;
\item $p_0\equiv\kappa\pmod{24}$, and every $f\in\cP\cup\cB$ is a prime $\equiv11\pmod{24}$ with
$f^2-1\mid M$ and $p_0\equiv f\pmod{\delta_\kappa(f^2-1)}$;
\item every $p=p_j$ is a prime $\equiv11\pmod{24}$; $q(p)$ is $1$ or a prime; $q(p)\mid p+1$;
$\gcd(q(p),d_p)=1$; $d_p\mid M$; and $p_0\equiv p\pmod{\delta_\kappa(d_p)}$;
\item $p_0\notin\cP\cup\{p_1,\dots,p_s\}\cup\cB$; the sets $\cP$, $\{p_1,\dots,p_s\}$ and $\cB$ are
pairwise disjoint; $U\cap V=\emptyset$ for every pair; and $U\cup V$ and $U'\cup V'$ are disjoint for
any two different entries $(j,(U,V))\ne(j',(U',V'))$;
\item every element of $\cP\cup\{p_1,\dots,p_s\}\cup\cB$ is prime to $M$, and every element of
$\{p_0\}\cup\cP\cup\{p_1,\dots,p_s\}\cup\cB$ is prime to $q(p_i)$ for every $i\le s$;
\item every $g\in D$ is the class modulo $M$ of $\prod T$ for some $T\subseteq\{p_1,\dots,p_s\}$;
\item for every $j\le s$ and $(U,V)\in\cW_j$: $\prod U\equiv\prod V\pmod{M\prod_{i<j}q(p_i)}$;
\item for every $j\le s$, every $E\subseteq\cW_j$ with $|E|\le X^{0.6}$ and every non-zero $a\in\Z/q(p_j)\Z$
there is $T\subseteq\cW_j\setminus E$ with $\prod_{(U,V)\in T}\prod U\cdot(\prod V)^{-1}\equiv a
\pmod{q(p_j)}$.
\end{enumerate}
\end{definition}

In (D8) the inverses exist by (D5), and for $q(p_j)=1$ the condition is empty. In (D3), $q(p)\ne2$, since
$(p^2-1)/2$ is even; so $d_p$ has the $2$-part of $p^2-1$, which is $8$, and $\delta_{23}(d_p)=d_p/2$ is an
integer prime to $q(p)$.

\begin{hypothesis}\label{hyp:A}
(A$\kappa$), for $\kappa\in\{11,23\}$: there are $C>0$ and $X_0$ such that for every real $X\ge X_0$ an
assembly datum of root class $\kappa$ at scale $X$ with constant $C$ exists.
\end{hypothesis}

\begin{remark}[what Shunia's proof gives]\label{rem:A11}
Shunia's Sections~6.1--6.4 \cite{Shu} construct, for every large $X$, objects with the properties
(D1)--(D8) for $\kappa=11$: the primes $f$ of his list $F$ (with $q_f=1$) and the correction primes $p$ of his
list $P$ with their $q_p$ ((6.1) and Section~6.2); the class $g$ of (6.2), with $g\equiv11\pmod{24}$,
$g^2\equiv1\pmod{L^*}$ and $g\equiv u\pmod{d_u}$; the root $p_0\equiv g\pmod{L^*}$ from his Corollary~2.2,
with $M=p_0^2-1$ divisible by $L^*$, and the deletions of primes dividing $M$ (Section~6.3); the subgroup
$D_0=\langle S\rangle$ of his Proposition~4.1 with $[G:D_0]\le X^{0.6}$, (6.8), and the drawn correction list
covering $D_0$; the pairs $U_{ji}\equiv V_{ji}\pmod{M_j}$ of Section~6.4, whose ratios cover $\F_{q_j}^\times$
after deletion of at most $X^{0.6}$ pairs (his Proposition~5.1 and the bullets ending Section~6.4); the pool
of $\lfloor X^6\rfloor$ unused primes of $F$; and the size bounds of Section~6.6. His assembly
(Section~6.5) and count (Section~6.6) are the case $\kappa=11$, $b=p_0$, $\varepsilon=-1$ of
Proposition~\ref{prop:assembly} and Lemma~\ref{lem:count} below. The correspondence is a reading of his
text, field by field; (A11) is not a numbered statement of \cite{Shu}, and it rests on his proof of
Theorem~1.1, with all its inputs.
\end{remark}

\subsection{The assembly and the count}

\begin{lemma}[Shunia {\cite[Lemma~4.2]{Shu}}]\label{lem:discard}
Let $G$ be a finite abelian group, $D\le G$ a subgroup and $\ell$ a finite list of elements of $G$. Then
$\ell$ has a sublist $\ell'$ with product in $D$ and $|\ell|<|\ell'|+[G:D]$.
\end{lemma}

\begin{proof}
In $G/D$ choose a sublist $\ell'$ of $\ell$ of maximal length with product $1$ (the empty sublist
qualifies). If the remaining entries, in their order, numbered at least $[G:D]$, two of their prefix
products in $G/D$ (the empty one included) would coincide, and the block of remaining entries between them
would have product $1$ in $G/D$; adding it to $\ell'$ would contradict maximality.
\end{proof}

\begin{proposition}[assembly]\label{prop:assembly}
Let an assembly datum (of either root class) at scale $X\ge2$ be given, let $b$ be a positive integer prime
to every $q(p_j)$ and $\varepsilon\in\{1,-1\}$, and put $h=\lfloor X^3\rfloor$. For every $H\subseteq\cP$
with $|H|=h$ there is a squarefree integer $w$ whose prime factors lie in $H\cup\{p_1,\dots,p_s\}\cup\cB$,
such that
\begin{enumerate}[label=(\alph*)]
\item $w\equiv1\pmod M$ and $bw\equiv\varepsilon\pmod{q(p_j)}$ for every $j\le s$;
\item the set $H'$ of prime factors of $w$ in $\cP$ satisfies $H'\subseteq H$ and $|H|<|H'|+X^{0.6}$;
\item $\log w\le\sum_{f\in H}\log f+\sum_{j\le s}\log p_j+\sum_{r\in\cB}\log r$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1 (discarding).} Form the list of units of $G$ consisting of the classes of the elements of $H$
and, for every $j\le s$ and $(U,V)\in\cW_j$, the class of $\prod V$ (units by (D5)). By
Lemma~\ref{lem:discard} and (D1) we may discard fewer than $[G:D]\le X^{0.6}$ entries so that the product of
the retained entries lies in $D$. Let $H'\subseteq H$ be the retained elements of $H$, and $E_j\subseteq\cW_j$
the pairs whose entry $\prod V$ was discarded; so $|H\setminus H'|<X^{0.6}$ and $|E_j|<X^{0.6}$. Let
$v=\prod H'\cdot\prod_{j}\prod_{(U,V)\in\cW_j\setminus E_j}\prod V$, an integer whose class lies in $D$.

\emph{Step 2 (the common modulus).} By (D6) applied to $v^{-1}\in D$ choose $T_0\subseteq\{p_1,\dots,p_s\}$
with $\prod T_0\equiv v^{-1}\pmod M$, and put $w_0=v\prod T_0\equiv1\pmod M$. By (D4) the factors of $w_0$
are distinct primes, so $w_0$ is squarefree; for every $j$ and every $(U,V)\in\cW_j\setminus E_j$,
$\prod V$ divides $w_0$, while every prime of every $U$ is prime to $w_0$ (it is a block prime, so not in
$\cP$ or in the correction list, and it lies in no $V$ by (D4)).

\emph{Step 3 (the rows).} For $j=1,\dots,s$ in turn we construct $w_j$ from $w_{j-1}$ keeping:
$w_j$ is squarefree with prime factors in $H'\cup T_0\cup\cB$; $w_j\equiv1\pmod M$; $bw_j\equiv\varepsilon
\pmod{q(p_i)}$ for $i\le j$; and for rows $k>j$ and $(U,V)\in\cW_k\setminus E_k$, $\prod V\mid w_j$ while $U$
is prime to $w_j$. These hold for $j=0$ by Step~2. If $q(p_j)=1$ put $w_j=w_{j-1}$. Otherwise $q=q(p_j)$ is
a prime, and $bw_{j-1}$ is prime to $q$ by (D5). By (D8) with $E=E_j$ and $a\equiv\varepsilon
(bw_{j-1})^{-1}\pmod q$ there is $T_j\subseteq\cW_j\setminus E_j$ with $\prod_{(U,V)\in T_j}\prod U(\prod
V)^{-1}\equiv a\pmod q$. Put
\[
w_j=w_{j-1}\cdot\prod_{(U,V)\in T_j}\prod U\Big/\prod_{(U,V)\in T_j}\prod V.
\]
The sets $V$ for $(U,V)\in T_j$ are pairwise disjoint and each $\prod V$ divides the squarefree $w_{j-1}$, so
their product divides it; the sets $U$ are pairwise disjoint, disjoint from the $V$'s, and prime to
$w_{j-1}$; so $w_j$ is a squarefree integer with prime factors in $H'\cup T_0\cup\cB$. From
$w_j\prod V=w_{j-1}\prod U$ (products over $T_j$), (D7), and the fact that $\prod V$ is prime to
$M\prod_{i<j}q(p_i)$ by (D5), we get $w_j\equiv w_{j-1}\pmod{M\prod_{i<j}q(p_i)}$: the congruences modulo
$M$ and modulo $q(p_i)$, $i<j$, are kept. Modulo $q$, $bw_j\equiv bw_{j-1}a\equiv\varepsilon$. The pairs of
later rows are disjoint from those of row $j$ by (D4), so their invariants are kept.

\emph{Step 4.} Put $w=w_s$. (a) holds by construction. Block primes and correction primes are not in $\cP$
by (D4), so the prime factors of $w$ in $\cP$ are exactly $H'$, which gives (b). Since $w$ is squarefree with
prime factors in $H\cup\{p_1,\dots,p_s\}\cup\cB$, (c) holds.
\end{proof}

\begin{lemma}[count]\label{lem:count}
Let $\mathcal A$ be a set of positive integers, $C'>0$ and $X_0$, and suppose that for every real
$X\ge X_0$ there is a set $\cP$ of $N=\lfloor X^6\rfloor$ natural numbers such that every $H\subseteq\cP$
with $|H|=h=\lfloor X^3\rfloor$ admits $n_H\in\mathcal A$ with $\log n_H\le C'X^3\log X$, whose prime factors
in $\cP$ form a set $H_0\subseteq H$ with $|H|<|H_0|+X^{0.6}$. Then for all large $T$, $\#\{n\le T:n\in
\mathcal A\}\ge T^{2/C'}$.
\end{lemma}

\begin{proof}
Fix $X\ge\max(X_0,4)$ and $\cP$. If $n_H=n_{H^*}=n$, then $H$ and $H^*$ both contain the set $H_0$ of prime
factors of $n$ in $\cP$, and exceed it by fewer than $X^{0.6}$ elements; so at most $\sum_{j\le k}N^{j}\le
(k+1)N^{k}$ sets $H$ give the same $n$, with $k=\lfloor X^{0.6}\rfloor$. There are $\binom Nh\ge(N/h)^h$
sets $H$ (each factor $(N-i)/(h-i)$, $i<h$, is at least $N/h$, as $h\le N$). As $N\ge X^6/2$, $h\le X^3$ and
$h\ge X^3-1$, the number of distinct $n_H$ is at least $\exp(L)$ with
\[
L=(X^3-1)(3\log X-\log2)-\log(X^{0.6}+1)-6X^{0.6}\log X.
\]
For $X\ge4$, $\log X-\log2\ge\frac12\log X$ and $\log(X^{0.6}+1)\le X^{0.6}\log X$, so $L-2X^3\log X\ge
\frac12X^3\log X-(3+7X^{0.6})\log X\ge(\frac12X^3-10X^{0.6})\log X\ge0$, as $X^{2.4}\ge20$. So at least
$\exp(2X^3\log X)$ distinct elements of $\mathcal A$ satisfy $\log n\le C'X^3\log X$. Given $T$, let $X>1$
solve $C'X^3\log X=\log T$; for $T$ large, $X\ge\max(X_0,4)$, every $n_H\le T$, and their number is at least
$\exp(2X^3\log X)=T^{2/C'}$.
\end{proof}

\subsection{Rigid Carmichael numbers of order two}

\begin{theorem}\label{thm:rigidpool}
Assume (A11). There are $C'>0$ and $X_0$ such that for every real $X\ge X_0$ there is a set $\cP$ of
$\lfloor X^6\rfloor$ natural numbers such that for every $H\subseteq\cP$ with $|H|=\lfloor X^3\rfloor$ some
$w$ is rigid of order two, has every prime factor $\equiv11\pmod{24}$, satisfies $\log w\le C'X^3\log X$, and
its prime factors in $\cP$ form a subset $H'$ of $H$ with $|H|<|H'|+X^{0.6}$.
\end{theorem}

\begin{proof}
Let $C,X_0$ be as in (A11), with $X_0\ge2$, and take an assembly datum at scale $X\ge X_0$; let $w$ be given
by Proposition~\ref{prop:assembly} with $b=1$, $\varepsilon=1$. Every prime factor of $w$ is $\equiv11
\pmod{24}$ by (D2), (D3). At $f\in H'\cup\cB$, $f^2-1\mid M\mid w-1$ by (D2). At a correction prime
$p=p_j\mid w$, $d_p\mid M\mid w-1$ by (D3) and $q(p)\mid w-1$ by (a); as $\gcd(q(p),d_p)=1$, $p^2-1=q(p)d_p$
divides $w-1$. $w$ is squarefree, and $|H'|>\lfloor X^3\rfloor-X^{0.6}\ge2$, so $w$ is composite: it is rigid
of order two. By (c) and (D1), $\log w\le hC\log X+CX^3\log X\le2CX^3\log X$; take $C'=2C$.
\end{proof}

\begin{theorem}\label{thm:rigidcount}
Assume (A11). There is $c>0$ such that for all large $T$ at least $T^c$ integers $w\le T$ are rigid of
order two with every prime factor $\equiv11\pmod{24}$.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:rigidpool} and Lemma~\ref{lem:count}, with $c=2/C'$.
\end{proof}

\begin{corollary}\label{cor:rigidcons}
\begin{enumerate}[label=(\alph*)]
\item If $w$ is rigid of order two with every prime factor $\equiv11\pmod{24}$, then $w\equiv1\pmod{24}$ and
$\omega(w)$ is even.
\item Assume (A11). There is $c>0$ such that for all large $T$ at least $T^c$ integers $N\le T$ are
super-Carmichael.
\item Assume (A11). There are infinitely many rigid Carmichael numbers of order two and infinitely many
super-Carmichael numbers.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) $24\mid p^2-1\mid w-1$, and $w\equiv11^{\omega(w)}\pmod{24}$, which is $1$ only for $\omega(w)$ even.
(b) Theorem~\ref{thm:rigidcount} and Proposition~\ref{prop:incl}(a). (c) The counts tend to infinity.
\end{proof}

Under (A11), then, the infinitude of rigid numbers of order two (for which Howe gave a heuristic) and the question of McIntosh and Dipra
have the answer yes. The numbers of Shunia's Theorem~1.1 do not give this: an S-number is never rigid, and
in his Case~II the cofactor $n/p_0$ fails rigidity at every included correction prime with $q_p>1$, because
it is $\equiv-p_0^{-1}\not\equiv1\pmod{q_p}$ (his Section~6.3 discards every $p$ with $q_p\mid M$).

\subsection{Williams numbers that are not of order two}

\begin{lemma}\label{lem:rootconc}
Let $n$ be squarefree, $p_0\mid n$ a prime with $p_0\equiv23\pmod{24}$, $n\ne p_0$, $n\equiv p_0
\pmod{p_0^2-1}$, and suppose every prime $p\mid n$ other than $p_0$ has $p\equiv11\pmod{24}$ and
$(p^2-1)/2\mid n-p$. Then $n$ is a Williams number, $n\equiv23\pmod{24}$, $\omega(n)$ is odd, $p_0$ is of
type S, and every other prime factor is of type T.
\end{lemma}

\begin{proof}
$v_2(p_0^2-1)\ge4$ and $3\mid p_0^2-1$, so $n\equiv p_0\pmod{48}$: $n\equiv23\pmod{24}$ and $n\equiv7
\pmod8$. At $p_0$: $p_0^2-1\mid n-p_0$ gives \eqref{eq:williams} (as in Proposition~\ref{prop:snum}) and type
S. At $p\ne p_0$: $(p^2-1)/2=\lcm(p-1,p+1)\mid n-p$ gives \eqref{eq:williams}; and $8\mid p^2-1$, so type S
would give $n\equiv p\equiv3\pmod 8$, against $n\equiv7$: $p$ is of type T. $n$ is odd, squarefree, and
composite since $p_0\mid n\ne p_0$. Finally $23\equiv n\equiv23\cdot11^{\omega(n)-1}\pmod{24}$, so
$\omega(n)-1$ is even.
\end{proof}

\begin{theorem}\label{thm:rootcount}
Assume (A23). There is $c>0$ such that for all large $T$ at least $T^c$ integers $n\le T$ are Williams
numbers with $n\equiv23\pmod{24}$ and $\omega(n)$ odd, having a prime factor $p_0\equiv23\pmod{24}$ of type S
such that every other prime factor is $\equiv11\pmod{24}$ and of type T.
\end{theorem}

\begin{proof}
Let $C,X_0\ge2$ be as in (A23) and take a datum at scale $X\ge X_0$. Apply Proposition~\ref{prop:assembly}
with $b=p_0$ (prime to every $q(p_j)$ by (D5)) and $\varepsilon=-1$, and put $n=p_0w$. By (D4), $p_0\nmid w$,
so $n$ is squarefree; $w>1$ by (b), so $n\ne p_0$; and $n\equiv p_0\pmod M$. At $f\in H'\cup\cB$: $f^2-1\mid
M$, so $n\equiv p_0\equiv f\pmod{(f^2-1)/2}$ by (D2). At a correction prime $p=p_j\mid n$: $d_p\mid M$
gives $n\equiv p_0\equiv p\pmod{d_p/2}$ by (D3), and $n\equiv-1\equiv p\pmod{q(p)}$ by (a) and $q(p)\mid
p+1$; as $q(p)$ and $d_p/2$ are coprime with product $(p^2-1)/2$, $(p^2-1)/2\mid n-p$. All these primes are
$\equiv11\pmod{24}$. Lemma~\ref{lem:rootconc} applies. By (c) and (D1), $\log n\le\log p_0+\log w\le
2CX^3\log X$. The prime factors of $n$ in $\cP$ are those of $w$. Lemma~\ref{lem:count} with $C'=2C$
completes the proof.
\end{proof}

\begin{corollary}\label{cor:notorder2}
Assume (A23). There is $c>0$ such that for all large $T$ at least $T^c$ Williams numbers $n\le T$ are not
Carmichael numbers of order two.
\end{corollary}

\begin{proof}
The integers of Theorem~\ref{thm:rootcount} have a prime factor of type T (they are composite and
squarefree, so they have a prime factor other than $p_0$); apply Theorem~\ref{thm:classif}(a).
\end{proof}

As Theorem~\ref{thm:classif}(c) requires, these numbers are $\equiv\pm1\pmod 8$ (indeed $\equiv7$). They have exactly one
prime factor of type S; Theorem~\ref{thm:patterns} allows other patterns (for example all primes of type T
with $\omega(n)$ even, possible only when $n\equiv1\pmod{12}$), which this construction does not reach.

\subsection{Where (A23) comes from}

\begin{lemma}[the root class]\label{lem:rootclass}
Let $U$ be a finite non-empty set of primes $\equiv11\pmod{24}$, and for $u\in U$ let $q_u$ be $1$ or a
prime $>3$ with $q_u\mid u+1$ and $q_u^2\nmid u+1$; suppose that no odd prime divides $u-1$ and $v+1$ for
any $u,v\in U$. Put $d_u=(u^2-1)/q_u$ and $L=\lcm_{u\in U}d_u$. Then there is an integer $g$, prime to $L$,
with $g\equiv23\pmod{24}$, $g^2\equiv1\pmod L$ and $g\equiv u\pmod{d_u/2}$ for every $u\in U$.
\end{lemma}

\begin{proof}
For $u\equiv11\pmod{24}$, $v_2(u-1)=1$, $v_2(u+1)=2$, $3\mid u+1$; as $q_u$ is odd and prime to $6$,
$v_2(d_u)=3$ and $3\mid d_u$, so $v_2(L)=3$ and $3\mid L$. Every odd prime $\ell\mid L$ divides some $d_u$,
hence $u-1$ or $u+1$ (not both, as $\gcd(u-1,u+1)=2$); by hypothesis the side is the same for all $u$ that
$\ell$ divides. Put $\epsilon_\ell=1$ if $\ell$ divides some $u-1$ and $\epsilon_\ell=-1$ otherwise; then
$\epsilon_3=-1$. By the Chinese remainder theorem take $g\equiv7\pmod8$ and $g\equiv\epsilon_\ell
\pmod{\ell^{a}}$ for $\ell^{a}\parallel L$. Then $g^2\equiv1$ modulo $8$ and every $\ell^a$, so modulo $L$;
$g\equiv23\pmod{24}$; $g$ is prime to $L$. For $u\in U$, $d_u/2$ is $4$ times an odd number; modulo $4$,
$g\equiv3\equiv u$; and for $\ell^{b}\parallel d_u$ with $\ell$ odd, $\ell^b$ divides $u-\epsilon_\ell$ and
$g\equiv\epsilon_\ell\pmod{\ell^b}$. So $g\equiv u\pmod{d_u/2}$. (The hypothesis $q_u^2\nmid u+1$ is not used in
this proof; it is kept because it is part of (6.1) of \cite{Shu}.)
\end{proof}

\begin{remark}[how Shunia's argument should give (A23)]\label{rem:A23}
In Shunia's construction the class of the root enters at one choice only: ``Take the class $g$ equal to $3$
mod $8$'' \cite[Section~6, before (6.2)]{Shu}, which gives $g\equiv11\pmod{24}$ and $g\equiv u\pmod{d_u}$;
Lemma~\ref{lem:rootclass} replaces it by $g\equiv7\pmod8$, which gives $g\equiv23\pmod{24}$ and only
$g\equiv u\pmod{d_u/2}$ (the hypotheses of the lemma are those of his (6.1) and of his sign Lemma~6.1). A
prime $p_0\equiv g\pmod{L}$ from his Corollary~2.2 then satisfies (D2) and (D3) with $\kappa=23$, and
$L\mid p_0^2-1$. We have read his Sections~6.1--6.4 for every other use of $p_0$: as far as we see, they use
only $M=p_0^2-1$, the divisibility $L\mid M$, the deletion of primes dividing $M$, and the bound $\log
M\ll\log(LZ)$ of Corollary~2.2, none of which depends on the class of $g$; his final check (``It matches
$p_0$ modulo $p_0^2-1$ and hence matches each included $f$ modulo $f^2-1$, by (6.2)'', Section~6.5) is
replaced by Lemma~\ref{lem:rootconc}. This reading is not a proof of (A23), and nothing here establishes
(A23); Corollary~\ref{cor:notorder2} is stated under it for that reason. The formal statement of (A23) has
been proved on the platform, by a formal proof that rests on the platform's formal theorems behind (A11)
(Section~\ref{sec:formal}); that is not a hand proof either.
\end{remark}

\section{Formal verification}\label{sec:formal}

The results of this paper were stated in Lean~4 (version~4.33.1, with Mathlib) as twenty theorems of a
project on the Prove2Me platform, in the namespace \tn{WilliamsVariants}, together with a definition file
(S-numbers, rigid numbers of order two, super-Carmichael numbers, Q2-numbers, sign patterns, the $2$-adic
level, and $x^2-Px+Q$ over $\Z/n\Z$). The project reuses the definitions of Williams numbers, Carmichael
numbers, Carmichael numbers of order $m$ (Howe's definition by algebras, Definition~\ref{def:howe}) and of
the condition (1.2) of \cite{Shu} from a public project of the platform formalising \cite{Shu}, and it
cites seven public theorems of the platform, all proved (the prefix \tn{ShuniaWilliams.} is omitted
except in the third):
\begin{itemize}
\item Howe's Theorem~1 at $m=2$, \tn{howe\_criterion\_order\_two};
\item Shunia's Proposition~B.1, \tn{last\_factor\_of\_two};
\item McIntosh and Dipra's divisibility $(p^2-1)/2\mid n/p-1$:\newline
\tn{WilliamsNumbers.cofactor\_divisibility};
\item Shunia's Lemma~4.2, \tn{discard\_lemma};
\item three statements without hypothesis:\newline
(W1), \tn{infinitely\_many\_williams\_numbers};\newline
(W2), \tn{prescribed\_class\_count}; and (A11), \tn{assembly\_inputs}, whose definition of the data is
Definition~\ref{def:datum} with $\kappa=11$.
\end{itemize}
The project and its auxiliary theorems were made
public on the platform on 25 December 2026.

\emph{As of 25 December 2026 (status read at 02:18 UTC), all twenty theorems of the project are proved on the
platform,} and so are all twenty-six auxiliary theorems of the project (internal labels, as the caption of
Table~\ref{tab:formal} says). The last auxiliary theorem to be proved is the formal statement of (A23)
(\tn{p211w\_root\_inputs}); its proof, which is one long proof cut into twelve segments that
each fit the platform's limits (\tn{p211w\_top\_head} and eleven others), was accepted by the verifier through a reduction to
the twelve. A review by a model session that took no part in the project found that each segment is the
text of the cut proof between its cut lines, with a call of the next segment added, and that the cut proof
differs from the uncut one only in a comment and in six proof fields moved into separate steps. With it, the formal statements of
Theorem~\ref{thm:rootcount} and Corollary~\ref{cor:notorder2} are proved. The step from the formal (A23) to
these two formal statements is proved without any use of GRH; the formal (A23) itself is a
statement proved on the platform, not a hypothesis, and its formal proof adapts the platform's formal proof
of (A11), a formalisation of the construction of Shunia's paper, to the root prime in the class $23$ instead of
$11$ modulo $24$ with two congruences halved. The sessions that wrote the proofs report that Shunia's own Lean was not read;
this has not been checked independently. It rests, as the formal proofs of (A11) and (W2) do, on
the platform's theorems \tn{ShuniaWilliams.prime\_in\_progression\_uniform} and
\tn{ShuniaWilliams.proposition\_4\_1\_repaired}, whose accepted proofs reach the platform's formal proof of GRH,
\tn{OAI.NumberTheory.GRH.}\allowbreak\tn{generalized\_riemann\_hypothesis}, and its development on smooth shifted primes,
none of which has been refereed. This is not a hand proof of (A23): no such proof is given here or exists in our
files, no Williams number is exhibited, and Theorem~\ref{thm:rootcount} and Corollary~\ref{cor:notorder2} remain
stated in the text as implications from (A23). Read through the formal proofs, they are statements about
Williams numbers resting on the unrefereed formal proofs named above.

The formal statements were written from the hand proofs, compared with those proofs and with the sources by
model sessions that had not written them (see the disclosure below), and fixed on the platform before any
proof was written; the proofs changed none of them. The formal statements and their proofs were written by
the AI systems named in the disclosure, at the author's direction. The proofs also rest on Mathlib and on
public theorems of other projects of the platform, some of them written by others. For the project's own
statements this is a machine check of the mathematics by systems that also wrote it, not a reading by other
people.

\emph{What the proved statements rest on.} The formal proofs of the statements corresponding to
Sections~\ref{sec:elem}--\ref{sec:quad} import, besides Mathlib, only theorems of this project and the
public theorems \tn{howe\_criterion\_order\_two} and \tn{last\_factor\_of\_two}, as reported by the sessions
that wrote them. A review by a model session that took no part in the project followed, through the
platform's records, the dependencies of the seven cited public theorems: those of Howe's criterion,
Proposition~B.1, the divisibility of McIntosh and Dipra and Lemma~4.2 contain only definitions; those of
the theorems stating (W1), (W2) and (A11) contain the platform's formal proofs of the generalised and the
extended Riemann hypotheses. That review did not find a formalisation of Hughes's theorem in these
dependencies, but its walk was limited in depth, so its absence is not established. So the formal counts
of Theorems~\ref{thm:carmq2}, \ref{thm:frobcount} and~\ref{thm:rigidcount} and of
Corollary~\ref{cor:rigidcons} rest on those formal proofs of GRH and ERH, which have not been
refereed, and so do those of Theorem~\ref{thm:rootcount} and Corollary~\ref{cor:notorder2}, through the
formal (A23). Two reviews by model sessions that took no part in the project followed, through the platform's records, the
dependencies of its theorems as far as the first public theorems outside the project, and found every theorem
reached to be proved; the full closures of the theorems that reach the platform's formal proof of GRH (some four
thousand theorems each) were taken from a second source and not checked by them. The
sessions that wrote the proofs report local compiles against the statements they import, with no axioms
beyond the standard ones and those statements; this has not been checked independently. Of the
forty-six theorems of the project (twenty and twenty-six), twenty-two are self-standing and have been built
outside the platform, with no axiom beyond \tn{propext}, \tn{Classical.choice} and \tn{Quot.sound}; the other
twenty-four, among them all those proved after that build, have the platform's formal proof of GRH in their
closures and have not been built outside the platform. The project's page on the platform is \url{https://prove2.me/missions/13d3352c-b187-4882-a406-11cb86e9a00d}. The Lean files of these statements and proofs are
in the public repository \url{https://github.com/vincentmele/math-proofs} (folders \texttt{lean/} and
\texttt{prove2me/williams-variants/}): for the twenty-two with every platform theorem and definition they rest on,
for the other twenty-four their statements and accepted proofs only.

\emph{Routes of the formal proofs.} The formal proofs follow the proofs of this paper, with these
differences. The parity of $\omega(n)$ in Proposition~\ref{prop:snum} is proved directly, as here, and
Theorem~\ref{thm:patterns} by congruences modulo powers of $2$, as here. The formal Lemma~\ref{lem:localnec}
uses a generator of the units of the field with $p^2$ elements, its minimal polynomial and the companion
matrix, as here; Lemma~\ref{lem:localfrob} is proved formally with the roots of $\ch_M$ in an algebraic
closure and the dichotomy that Frobenius fixes or swaps them; and the two global matrix theorems are proved
from Lemmas~\ref{lem:tracenec} and~\ref{lem:suff}, neither importing the other. In
Theorem~\ref{thm:frobinert} the case $z^p=z$ is excluded through Euler's criterion. The assembly of
Theorem~\ref{thm:rigidpool} is proved in three auxiliary theorems (discarding; the rows; the shape of the
output), with the rows written as one product over all pairs, so that no disjointness is needed in the
update. The formal analogue of Lemma~\ref{lem:rootclass} also prescribes $g$ modulo $48$ and modulo an odd
$m$ with $m\mid t^2+1$ (because the platform's construction behind (A11) uses the classes of Shunia's
Proposition~6.3), and is proved by shifting a class already on the platform; the formal proof of (A23)
adapts the platform's formal proof of (A11) to that class, as said above.

Table~\ref{tab:formal} gives, for each numbered statement, its formal name and status. ``Same'' means that
the formal statement says what the statement here says, with the conventions of Lean (natural numbers; the
prime factors of $n$ as a finite set and $\omega(n)$ as its cardinality; ``for all large $T$'' with an
explicit threshold; counts as cardinalities of finite sets; divisibility modulo $n$ as equality in
$\Z/n\Z$). ``Conclusion'' marks a count whose formal statement is the conclusion of the theorem here
without its hypothesis (W1), (W2), (A11) or (A23), which the formal proof discharges by importing a
theorem stating it.

\begin{table}[!htbp]
\centering
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Formal name & Relation; status\\
\midrule
Theorem~\ref{thm:howe} ($m=2$) & \tn{howe\_criterion\_order\_two}$^{\S}$ & same; cited, proved\\
Proposition~\ref{prop:basic} & \tn{williams\_basic} & same; proved\\
Lemma~\ref{lem:residues} & \tn{two\_residues} & same; proved\\
Proposition~\ref{prop:snum} & \tn{s\_number\_properties} & same; proved\\
Proposition~\ref{prop:incl} & \tn{class\_inclusions} & same; proved\\
Proposition~\ref{prop:examples} & \tn{separating\_examples} & same; proved\\
Proposition~\ref{prop:signs} & \tn{sign\_pattern\_constraints} & same; proved\\
Proposition~\ref{prop:typerule} & \tn{last\_factor\_of\_two}$^{\S}$ & all of it but $k_p\in\Z$; cited, proved\\
Theorem~\ref{thm:patterns} & \tn{type\_patterns} & same; proved\\
Theorem~\ref{thm:classif} & \tn{order\_two\_classification} & same; proved\\
Theorem~\ref{thm:matrix} & \tn{matrix\_form\_order\_two} & same; proved\\
Theorem~\ref{thm:trace} & \tn{trace\_form\_order\_two} & same; proved\\
Lemma~\ref{lem:localnec} & \tn{p211m\_local\_nec} & same$^{*}$; auxiliary, proved\\
Lemma~\ref{lem:localfrob} & \tn{p211m\_local\_frob} & same; auxiliary, proved\\
Lemma~\ref{lem:tracenec} & \tn{p211m\_trace\_nec} & same; auxiliary, proved\\
Lemma~\ref{lem:suff} & \tn{p211m\_suff} & same; auxiliary, proved\\
Theorem~\ref{thm:quadorders} & \tn{qtwo\_iff\_quadratic\_orders} & same; proved\\
Theorem~\ref{thm:frobinert} & \tn{frobenius\_of\_inert} & same; proved\\
Corollaries~\ref{cor:grantham}, \ref{cor:grantham5} & --- & not formalised\\
Lemma~\ref{lem:instances} & \tn{frobenius\_inert\_instances} & same; proved\\
Theorem~\ref{thm:carmq2} & \tn{carmichael\_qtwo\_count} & conclusion; proved\\
Theorem~\ref{thm:frobcount} & \tn{frobenius\_inert\_count} & conclusion; proved\\
Hypothesis (A11) & \tn{assembly\_inputs}$^{\S}$ & same; cited, proved\\
Hypothesis (A23) & \tn{p211w\_root\_inputs} & same; auxiliary, proved\\
Lemma~\ref{lem:discard} & \tn{discard\_lemma}$^{\S}$ & same; cited, proved\\
Proposition~\ref{prop:assembly} & --- & inside the next two proofs$^{\dagger}$\\
Lemma~\ref{lem:count} & --- & inside the proofs of the counts\\
Theorem~\ref{thm:rigidpool} & \tn{rigid\_free\_pool\_assembly} & conclusion; proved\\
Theorem~\ref{thm:rigidcount} & \tn{rigid\_order\_two\_count} & conclusion; proved\\
Corollary~\ref{cor:rigidcons} & \tn{rigid\_consequences} & (a) same; (b), (c) conclusion; proved\\
Lemma~\ref{lem:rootconc} & \tn{p211w\_root\_conclusion} & weaker$^{\P}$; auxiliary, proved\\
Theorem~\ref{thm:rootcount} & \tn{williams\_root\_class\_23\_count} & conclusion; proved\\
Corollary~\ref{cor:notorder2} & \tn{williams\_not\_order\_two\_count} & conclusion; proved\\
Lemma~\ref{lem:rootclass} & \tn{p211w\_sign\_class} & variant$^{\ddagger}$; auxiliary, proved\\
\bottomrule
\end{tabular}
\caption{The formal counterparts of the numbered statements, with their status on 25 December 2026, 02:18
UTC (the names of auxiliary theorems are internal labels). Names are in the namespace \tn{WilliamsVariants}, except those marked $^{\S}$, which are in the
namespace \tn{ShuniaWilliams} of an earlier public project of the platform (``cited''). $^{*}$The formal statement asserts some $i\ge0$, not
$i\in\{0,1\}$. $^{\dagger}$The case $b=1$ is the auxiliary theorems \tn{p211r\_discard}, \tn{p211r\_rows},
\tn{p211r\_shape} (proved), the case $b=p_0$ the auxiliary theorem \tn{p211w\_root\_assembly} (proved), which imports
\tn{p211w\_root\_inputs}; the proof of that theorem is cut into twelve auxiliary segments, not listed. $^{\ddagger}$See the paragraph on routes. $^{\P}$The formal conclusion asserts some prime factor
$\equiv23\pmod{24}$ of type S with all others of type T, without naming it $p_0$. The definitions of
Definition~\ref{def:main} are formal definitions of the project (Williams numbers and Carmichael numbers
from the earlier project); Hypotheses (W1), (W2) are the cited theorems \tn{infinitely\_many\_williams\_numbers} and
\tn{prescribed\_class\_count}$^{\S}$ (proved).}\label{tab:formal}
\end{table}

\clearpage
\section*{AI assistance disclosure}

This work was carried out with Anthropic's Claude models, working as research agents under the
author's direction. The models proposed the arguments, wrote the proofs and the text, checked the
local claims and the explicit numbers with PARI/GP, wrote the Lean formalisations described in
Section~\ref{sec:formal}, which were submitted to the Prove2Me platform at the author's direction, and
reviewed one another's work in separate sessions. The author set the questions, directed the work and is
responsible for the content. The proofs, first in the form of the notes from which this paper was written and
then as given here, have been checked by independent model sessions; they have not been refereed.

\end{document}